\documentclass[12pt,a4paper,oneside]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,textwidth=135mm,textheight=202mm,centering,headheight=17pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array}
\usepackage{microtype,fancyhdr,xcolor,tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[unicode]{hyperref}
\definecolor{ink}{RGB}{22,43,72}
\definecolor{sea}{RGB}{0,96,92}
\definecolor{rust}{RGB}{148,70,26}
\hypersetup{pdftitle={Projective and affine equivalence of rational polytopes are graph isomorphism complete},pdfauthor={David Ganz},pdfsubject={Equivalence of rational configurations under positive diagonal scaling and permutations},pdfcreator={LaTeX},colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb R}

\newcommand{\im}{\operatorname{im}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\cone}{\operatorname{cone}}

\newcommand{\diag}{\operatorname{diag}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\rank}{\operatorname{rank}}

\newcommand{\row}{\operatorname{row}}
\newcommand{\op}{\mathrm{op}}

\newcommand{\GI}{\textnormal{GI}}

\newcommand{\mc}{\mathcal C}
\newcommand{\mi}{\mathcal I}
\newcommand{\cP}{\mathcal P}

\newcommand{\one}{\mathbf 1}
\newcommand{\T}{\mathsf T}
\newcommand{\ltwo}{\log_2}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doo}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\ip}[2]{\left\langle #1,#2\right\rangle}
\title{\bfseries\color{ink}Projective and affine equivalence of rational polytopes are graph isomorphism complete}
\author{David Ganz}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We give deterministic polynomial-time many-one reductions to graph isomorphism for projective and affine equivalence of rational polytopes. The dimension is part of the input. Both polytopes may be given by vertices or both by inequalities. With the lower bounds of Kaibel and Schwartz this gives completeness in all four cases.

The main result concerns a list of rational subspaces. We recover exactly the permutations of coordinates and list entries that become isomorphisms after one common positive diagonal change of coordinates. We choose a relabelling-invariant point in a sum of basis polytopes and minimize a sum of log determinants. A bound on principal angles turns objective error into error in the normalized orthogonal projectors. A rational linear program gives a uniform gap for every incorrect alignment. This lets us encode all valid permutations in two finite graphs without testing exact equality of balanced entries.

We also treat simultaneous configurations of points and hyperplanes, polyhedra with recession directions, and the multiplicities of geometric witnesses. The lower-bound construction preserves individual graph isomorphisms.
\end{abstract}
\clearpage
\tableofcontents

\section{Which equivalence is being tested?}\label{intro}

Two convex polytopes can have the same face lattice and very different groups of geometric symmetries. Even when a proposed correspondence between their vertices is known, one must check geometric conditions to recognize a projectivity. The algorithmic issue addressed here arises one step earlier. How can one find the possible correspondences without searching through all permutations?

Kaibel and Schwartz \cite[Theorem~3 and p.~9 of the preprint]{KS} proved graph isomorphism hardness for the geometric problems and asked whether one can reduce them back to graph isomorphism. They considered two natural descriptions of each problem. A polytope can be the convex hull of a finite point list, or it can be cut out by finitely many affine inequalities. For a large cube the two lists differ exponentially in size. An algorithm that needs both lists may have no polynomial running-time bound in the prescribed input length.

\subsection{The four decisions}

A V-description specifies the convex hull of explicitly listed rational points. An H-description specifies the simultaneous solutions of explicitly listed weak linear inequalities with rational coefficients. We use real affine hulls. An affine equivalence is an affine isomorphism of those hulls taking one polytope onto the other. For projective equivalence we embed a hull with affine coordinates $x$ at height one and allow invertible linear maps in homogeneous coordinates, modulo nonzero scalars. The induced projectivity must be defined at every point of the first polytope and map it onto the second. In affine coordinates it has the form
\begin{equation}\label{fraction}
 x\longmapsto \frac{Mx+a}{b^\T x+\beta},
 \qquad
 \begin{pmatrix}M&a\\ b^\T&\beta\end{pmatrix}\text{ invertible}.
\end{equation}
Nonvanishing of the denominator on the polytope is part of this requirement. One may use different rational coordinate systems on the two hulls.

\begin{theorem}\label{main}
For nonempty bounded rational polytopes, each problem in the following table is complete for graph isomorphism under deterministic polynomial-time many-one reductions.
\[
\begin{array}{lcc}
\toprule
 &\text{Two V-descriptions}&\text{Two H-descriptions}\\
\midrule
 \text{Projective equivalence}&\GI\text{-complete}&\GI\text{-complete}\\
 \text{Affine equivalence}&\GI\text{-complete}&\GI\text{-complete}\\
\bottomrule
\end{array}
\]
The input dimension is unrestricted. The upper bounds permit redundant descriptions and polytopes of lower affine dimension. Whenever an equivalence exists there is one induced by rational data of polynomial bit length.
\end{theorem}

The graphs in a reduction are finite, simple and uncoloured. The reduction gets the two geometric inputs together and produces one pair of graphs. Each geometric comparison has a set of discrete witnesses, the permutations of extreme points or of facets induced by equivalences. Our graphs recover this entire set. The set of maps inducing any particular permutation can be infinite. We describe that distinction explicitly in Section~\ref{groups}.

The problem of comparing one V-description to one H-description has a different input convention. Theorem~\ref{main} concerns like descriptions. It also differs from comparing unlabelled face lattices, deciding abstract realizability, or requiring an integral change of basis. For the last restriction see Liu and Cai \cite{LC}. The affine V-problem is listed separately by Kaibel and Pfetsch \cite[Problem~19 in the preprint]{KP}.

\subsection{The main linear statement}

We identify vectors in $\R^m$ with columns. For a matrix $A$ with $m$ columns write $\row(A)=\im A^\T\subseteq\R^m$. For a permutation $\pi$ let $\Pi e_i=e_{\pi(i)}$. A permutation followed by a positive diagonal transformation is a positive monomial transformation. We usually write it in the opposite order $\Pi D$, with $D$ positive diagonal in the source labelling.

\begin{theorem}[Common scaling]\label{systems}
Let $S_1,\dots,S_k$ and $S'_1,\dots,S'_k$ be lists of subspaces of $\R^m$ given by rational bases. Coordinates and list entries may carry colours. In deterministic polynomial time one can construct two graphs whose isomorphisms correspond bijectively to the colour-preserving pairs $(\pi,\sigma)$ of permutations for which
\begin{equation}\label{action}
             S'_{\sigma(a)}=\Pi D S_a \qquad(1\le a\le k)
\end{equation}
for some common positive diagonal $D$. Given a pair, one can test it and, on success, compute such a $D$ with rational entries of polynomial bit length.
\end{theorem}

List entries of different dimensions can be handled in the same call. Repetitions and coordinates unused by some or all entries are allowed. With one subspace, a basis matrix of its rows records a vector configuration. A change of row basis is free. A positive coordinate scaling amounts to a change of the chosen representative on each ray. Thus this case is already adapted to cones. The list version allows one to couple several geometric requirements. For example, to compare points and hyperplanes together one can keep three subspaces recording a kernel, an image and the graph of a pairing map. They must transform by the same diagonal.

\begin{example}\label{toy}
Consider the two lines in $\R^2$ spanned by $(1,1)$ and $(1,q)$ with $q>0$. Give the lines and the coordinates distinct labels within each sort. Separately each line can be taken to the span of $(1,1)$ by a positive scaling. Together they can be taken to another such pair with parameter $q'$ exactly when $q=q'$. The first line forces the two scales to agree. Section~\ref{examples} computes the balanced projectors in this example and exhibits exponentially small differences on binary inputs.
\end{example}

\subsection{Three steps from a continuous action to a graph}

The orthogonal projector of a subspace transforms simply under a coordinate permutation. Its rows and columns are permuted together. A positive diagonal can change all of its entries. The first step chooses one tuple of projectors throughout each positive diagonal orbit, with no distinguished ordering of the coordinates or of the list.

For one matrix a natural approach is Barthe's radial isotropic position \cite{Barthe,AAS}. It prescribes a diagonal of a projector. Choosing the diagonal uniformly need not be possible. Even the relative interior in which the prescription makes sense can lie in a proper affine subspace of the expected hyperplane. We use a sum of basis polytopes and select a point by exact linear optimization. A quantitative interior property controls the size of a minimizing logarithmic scale. The selected vector prescribes the \emph{sum} of the projector diagonals.

The second step concerns accuracy. Computability of the minimizing scale to a useful precision could be sensitive to a nearly singular second derivative. We only need projectors. A determinant identity for orthonormal frames gives the estimate
\begin{equation}\label{introerror}
 \sum_{a=1}^k \norm{P_a(t)-P_a^*}_F^2
       \le 2\bigl(f(t)-\min f\bigr),
\end{equation}
where $t$ lists logarithmic parameters, $P_a(t)$ are the resulting projectors and $f$ is the convex objective. The constant is independent of the dimensions. A rational cutting-plane argument then provides the required accuracy.

Finally, correct permutations must survive every numerical decision in the reduction. For each proposed alignment, positive diagonal feasibility admits a rational linear formulation in the original coordinates. A determinant bound uniform over the permutations makes failure quantitatively visible in the balanced projectors. We cluster approximations to all the projector entries of both inputs together. Exact equality of isolated entries never has to be decided.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[box/.style={draw=ink!75,rounded corners=2pt,fill=ink!3,
minimum height=9mm,text width=47mm,align=center,font=\small},
arr/.style={-{Stealth[length=2mm]},thick,draw=sea}]
\node[box] (x) at (0,0) {Rational subspaces};
\node[box] (y) at (6.4,0) {Rational subspaces};
\node[box] (u) at (0,-1.75) {Balanced projectors\\to absolute error $\xi$};
\node[box] (v) at (6.4,-1.75) {Balanced projectors\\to absolute error $\xi$};
\node[box,text width=70mm,fill=sea!6] (z) at (3.2,-3.6) {Joint colours at scale $2\xi$};
\node[box,text width=70mm] (g) at (3.2,-5.05) {Two ordinary graphs};
\draw[arr] (x)--(u);\draw[arr] (y)--(v);
\draw[arr] (u)--(z);\draw[arr] (v)--(z);
\draw[arr] (z)--(g);
\end{tikzpicture}
\caption{The precision is chosen from common size bounds. The assignments of colours use both lists. Exact projector entries are absent from the output.}
\label{overview}
\end{figure}

\subsection{Relation to earlier methods}

Bremner, Dutour Sikiri\'c, Pasechnik, Rehn and Sch\"urmann \cite{BDPRS} distinguish symmetries of a fixed choice of generators from permutations realizable after changing the generators on their rays. The fixed-generator construction of \cite{BDS}, stated in \cite[Theorem~2]{BDPRS}, uses an inverse Gram matrix. For the second group they give a decomposition and a membership test for a supplied permutation in the indecomposable case \cite[Theorems~7 and 10]{BDPRS}. We will need the distinction even for a simplex. The V-version of affine equivalence follows directly from the fixed-generator projector construction. We include this short route separately. The extra issue for the projective upper bound is to choose scales without having a permutation in advance.

There is also a description in terms of a slack matrix. For polytopes with corresponding labels, projective equivalence is reflected in positive row and column scalings of the slack matrix \cite[Lemma~2.3]{GMTW}. That description is particularly useful in realization spaces \cite{GMTW,MW}. Materializing the whole matrix can be expensive for a one-sided input. We give both a reduction that avoids it and an application to when it is already supplied.

The convex argument draws on several well-developed parts of mathematics. The association of basis polytopes to diagonal actions on a Grassmannian is classical \cite{GGMS}. Existence and structure for a prescribed radial diagonal are treated in \cite{Barthe,AAS}. Algorithms for radial position and related scaling problems include \cite{HM,AAS,DR,JLT}. Polynomial-time questions for explicitly given torus representations and metric orbit problems are studied in \cite{Tor,Robust}. Our subspaces are given by bases, the coordinates of a full exterior power may be exponentially numerous, and an unknown permutation is part of the action. We only use a separation bound for this specific family of positive diagonal actions.

The proofs below include the optimization precision estimates, the reduction to ordinary graphs, and a lower bound with control of the witnesses. For clarity, we first give the linear preliminaries, then prove Theorem~\ref{systems}, and finally return to the geometry. The last sections treat other representations and show which extra information about the maps is recoverable.

\section{Testing an alignment}\label{align}

We work in the binary bit model. All lists and coordinate sets are explicit. Matrix entries are ratios of binary integers with nonzero denominator. Degrees of freedom and index counts are bounded by the input length even for an all-zero matrix. A basis of a zero space has no rows. We may use a common integer $h\ge1$ such that, after clearing denominators separately for each matrix, all its entries are integers of absolute value at most $2^h$. Multiplying by the product of denominators suffices. This adds their bit lengths and so $h$ has polynomial \emph{value} in the input length.

In this section two lists are already aligned. In general this means pulling the target spaces back by $\Pi^\T$ and ordering them by $\sigma$. A dimension mismatch immediately precludes the alignment. Fix a pair of equal-dimensional spaces $S,S'$ with row matrices $A,A'$ of full row rank $r$. For $r>0$ put
\begin{equation}\label{uno}
 P=A^\T(AA^\T)^{-1}A,\qquad
 P'=A'^\T(A'A'^\T)^{-1}A'.
\end{equation}
Use $P=0$ or $P'=0$ for a zero space. These are orthogonal projectors onto $S,S'$. Their operator norms are at most one and each has rational entries with a common denominator dividing its Gram determinant, interpreted as one for a matrix with no rows.

\begin{lemma}\label{fixed}
A positive diagonal $D$ takes $S$ onto $S'$ if and only if
\begin{equation}\label{LP}
                    (I-P')DP=0.
\end{equation}
A simultaneous solution for the lists exists if and only if the equations for all pairs admit a solution with every diagonal entry at least one.
\end{lemma}

\begin{proof}
Equation~\eqref{LP} says that $DPx\in S'$ for all $x$. Since $D$ is invertible and the dimensions are equal, the inclusion $DS\subseteq S'$ gives equality. Conversely that equality gives the equation. The constraints are homogeneous in the diagonal entries. One can divide all entries by their positive minimum.
\end{proof}

The equations are linear in the unknown diagonal. In particular the problem with permutations supplied has a polynomial-time rational solution procedure by linear programming \cite{Kha,GLS,Sch}. This elementary fact has a quantitative refinement which we will use for unknown permutations.

\subsection{One separation bound for all permutations}

Let $m,k\ge1$. Set
\begin{equation}\label{constants}
 W=(m!\,2^{mh})^2,\qquad G=2^m W,\qquad B=G^2.
\end{equation}
Every nonzero squared maximal minor of an input row matrix lies between 1 and $W$. By Cauchy--Binet its Gram determinant lies between 1 and $G$. All three numbers have polynomial bit length. For example
\[
    \ltwo G \le m+2m(h+m).
\]
These bounds also hold for the two aligned systems after arbitrary permutations.

Write $P_a,P'_a$ for the unscaled projectors. Define the residual
\begin{equation}\label{resid}
 \rho=\inf_{d_i\ge1}\ 
      \max_{a,i,j}\left|\left((I-P'_a)\diag(d)P_a\right)_{ij}\right|.
\end{equation}
The possibility of letting scales tend to infinity makes compactness unavailable directly. An exact linear program handles it.

\begin{proposition}\label{gapLP}
For every dimension-compatible alignment, either there is a common positive diagonal and $\rho=0$, or
\begin{equation}\label{gamma}
                 \rho\ge \gamma=\frac{1}{(m+1)!\,B^{m+1}}.
\end{equation}
In the former case a solution with entries at least one and numerator and denominator bounded by $\gamma^{-1}$ exists.
\end{proposition}

\begin{proof}
Minimize $z$ subject to $d_i\ge1$, $z\ge0$ and the two inequalities
\[
 -z \le \sum_{\ell=1}^m
 (\delta_{i\ell}-(P'_a)_{i\ell})(P_a)_{\ell j}\,d_\ell \le z
\]
for every $a,i,j$. Here $\delta_{i\ell}$ is the Kronecker delta. Multiply each such pair of inequalities by the product of the two relevant Gram determinants. All coefficients become integers of absolute value at most $B$. Indeed $I-P'_a$ is also an orthogonal projector, so each individual coefficient before clearing has magnitude at most one. The bounds on the variables are integral already.

The program is feasible by taking $d_i=1$ and $z$ large. Its feasible set contains no affine line, since each coordinate has a lower bound. A bounded-below linear objective on a nonempty pointed polyhedron has an optimal vertex \cite{Sch,Zie}. At such a vertex take $m+1$ linearly independent active rows. Cramer's rule gives the asserted bounds on numerators and denominators, using the determinant expansion. In particular a positive optimum is at least $\gamma$. A zero optimum is feasible at that vertex and gives precisely the desired diagonal by Lemma~\ref{fixed}.
\end{proof}

Only two Gram determinants enter a row of the linear program, even for long lists. The number of inequalities is at most $2km^2+m+1$. The bound in \eqref{gamma} depends on $m,h$, independently of the number of attempted permutations. We will use the bound without constructing any of their linear programs during the reduction.

\subsection{Exchange equations and the space of solutions}\label{edgesec}

For later use there is a second, multiplicative description of the same test. For one row matrix $A$ choose a set $I$ of $r$ independent columns and form
\[
                C=A_I^{-1}A.
\]
Order the pivot rows by $I$ so the columns in $I$ are the corresponding unit vectors. The \emph{exchange graph} on $[m]=\{1,\ldots,m\}$ has an edge $ij$ when $i\in I$, $j\notin I$ and $C_{ij}\ne0$. This holds exactly when replacing $i$ by $j$ in $I$ gives a basis. A zero column is isolated. If the rank is zero use the graph with no edges.

For the aligned target, $I$ must also be a basis. With the same conventions put $C'=(A'_I)^{-1}A'$. Equality $\row(A')=D\row(A)$ is equivalent to
\begin{equation}\label{mult}
                 C'_{ij}=C_{ij}\frac{d_j}{d_i}
             \quad (i\in I,\ j\notin I).
\end{equation}
In fact the reduced matrix for $AD$ is $\diag(d_i:i\in I)^{-1}CD$, and a row space with given pivot set has a unique such representative. If $I$ fails to be a basis for the target there is no solution.

Do this for each entry and take the union of all the exchange graphs, keeping parallel edges with their labels for the present computation. Matching zero patterns and matching signs on every nonzero entry are required. Each surviving edge now fixes a positive ratio $d_j/d_i$.

\begin{lemma}\label{forest}
Choose a spanning tree in each component of that union and one root per tree. Assign scale one to every root and propagate the required ratios along the tree paths, inverting a ratio when an edge is traversed backwards. An alignment is feasible if and only if all preliminary basis, support and sign tests pass and the resulting values agree on every remaining edge. All solutions are obtained by multiplying the propagated values by an arbitrary common positive factor on each component.
\end{lemma}

\begin{proof}
Any solution has the propagated ratios on tree paths. The ratio on an additional edge must therefore equal the quotient of the propagated scales. Conversely these tests establish \eqref{mult} for every space. Positivity and invertibility then give the equalities of spaces. Free root scales describe every choice.
\end{proof}

The propagation involves products of at most $m-1$ ratios of reduced entries, each a quotient of minors. Consequently it gives a direct polynomial-bit recovery procedure independently of the linear programming bound. This is useful when a map, rather than a decision, is requested.

\begin{example}\label{exampleoverlap}
The spaces spanned by $(1,1,0)^\T$ and $(0,1,1)^\T$ have exchange edges $12$ and $23$. Together they force a single common scaling for a diagonal stabilizer, even though each space separately admits two free factors. Add a third line spanned by $(1,0,1)^\T$. In a proposed target let the three spanning vectors have the same supports, with the first nonzero entry normalized to one and second entries $u,v,w>0$. The cycle test is $w=uv$. Relation \eqref{LP} linearizes exactly the same constraint by introducing the three unknown scales.
\end{example}

\section{An equivariant interior point}\label{poly}

The diagonal orbit has trivial directions coming from the free component factors in Lemma~\ref{forest}. We choose an interior point relative to its effective directions. The choice will be independent of any pivot sets or tie-breaking orders used to compute it.

\subsection{A sum of basis polytopes}

For the row matrix $A_a$ of rank $r_a$ let $\mi_a$ consist of its column bases. Put $v_I=\sum_{i\in I}e_i$ and
\[
 \cP_a=\conv\{v_I:I\in\mi_a\},\qquad
 \cP=\cP_1+\cdots+\cP_k.
\]
The plus sign denotes Minkowski sum. If $r_a=0$, the sole basis is the empty set. Points of $\cP$ have entries in $[0,k]$ and coordinate sum $\sum_a r_a$. Write $L$ for the linear span of differences of points of $\cP$.

\begin{lemma}\label{intrinsic}
Let $\mc$ be the components of the union of the exchange graphs for any choice of bases. Then
\begin{equation}\label{compL}
 L=\left\{x\in\R^m:\sum_{i\in C}x_i=0
                       \text{ for every }C\in\mc\right\}.
\end{equation}
In particular the partition $\mc$ is intrinsic to $\cP$. A positive diagonal stabilizes all the spaces exactly when it is constant on each component.
\end{lemma}

\begin{proof}
Fix one matrix in its reduced coordinates. Every column is supported in the pivot indices of its own component. The corresponding spans are a direct sum and any basis has to supply exactly the dimension of each summand there. The statement remains true on grouping these components into components of the union. Thus the sums in \eqref{compL} vanish on every difference.

Conversely each exchange gives $e_j-e_i$ as the difference of two points in one $\cP_a$, hence as a difference in $\cP$ by holding the other points fixed. Along paths we obtain every difference within a component. These generate the space in \eqref{compL}. The partition can be recovered by testing $e_i-e_j\in L$. The stabilizer statement follows from Lemma~\ref{forest} applied to an identical target.
\end{proof}

For a set $J\subseteq[m]$ write $x(J)=\sum_{i\in J}x_i$ and define
\[
       b(J)=\sum_{a=1}^k \rank (A_a)_J.
\]
Here $(A_a)_J$ is the submatrix of columns with indices in $J$. The next description is the matroid greedy argument of Edmonds \cite{Edm}, applied to each summand.

\begin{lemma}\label{baseineq}
One has
\begin{equation}\label{baseform}
 \cP=\{x:x([m])=b([m]),\quad x(J)\le b(J)
                                   \text{ for all }J\subseteq[m]\}.
\end{equation}
There is a deterministic polynomial-time strong separation procedure for this description on rational query points.
\end{lemma}

\begin{proof}
Every sum of bases satisfies the constraints. For an arbitrary weight vector, order the coordinates so $w_1\ge\cdots\ge w_m$ in the new order. With $J_i$ the first $i$ coordinates we have
\[
 w\cdot x=w_m b([m])+\sum_{i<m}(w_i-w_{i+1})x(J_i).
\]
Greedily insert each new independent column in order, separately for each matrix. The selected columns in any prefix span that prefix and are independent. Thus the sum of the resulting basis vectors attains every upper bound $b(J_i)$ simultaneously. This proves the inequality description by separation. It also proves boundedness, which follows directly by applying the inequalities to singletons and complements.

For separation, equality of the total is checked directly. When that equality holds, minimize $b(J)-x(J)$ over subsets. The rank of a column set is submodular by the dimension formula for a sum of spans. Subtracting the modular function $x(J)$ preserves submodularity. Clear a common positive denominator for the query and use polynomial-time submodular minimization \cite{IFF}. Each function value is computed by rational elimination and has polynomial bit length in the input and query. A negative minimum returns a violated row, and a nonnegative minimum proves membership.
\end{proof}

\subsection{Room for transfers}

Set $\delta=1/(2m^2)$. Define a closed convex set
\begin{equation}\label{core}
 \mathcal K=\bigl\{c\in\cP:\ 
 c+\delta(e_i-e_j)\in\cP\text{ for all }i,j
          \text{ in a common component}\bigr\}.
\end{equation}
The pairs are ordered. Thus both directions are required even if only one is an exchange at the chosen bases.

\begin{lemma}\label{corefeas}
The set $\mathcal K$ is nonempty and lies in the relative interior of $\cP$.
\end{lemma}

\begin{proof}
Choose one basis per matrix. Let $p_0$ be the sum of their incidence vectors. Take a spanning forest of the union of exchange graphs. For each forest edge $e$ perform one corresponding exchange in one matrix leaving all others unchanged, and let $p_e$ be the resulting sum. With $l$ forest edges, take
\[
                   \bar c=\frac{p_0+\sum_e p_e}{1+l}.
\]
Every coefficient is at least $1/m$. Each difference $e_i-e_j$ in \eqref{core} is a signed sum along a path of at most $m-1$ vectors $p_e-p_0$. Adding $\delta$ times that sum changes any coefficient by at most $(m-1)\delta<1/m$ and preserves their sum. This proves feasibility.

For any feasible $c$ the convex hull of the permitted translates contains a neighbourhood of $c$ in $c+L$. For example choose a basis of $L$ from the forest differences and take both signs of its $\delta$-multiples. Their convex hull translated to $c$ contains a relative neighbourhood. If $L=0$, $\cP$ is a singleton and the assertion holds as well.
\end{proof}

The forest average was used to establish existence. Different forests can give different averages, so an arbitrary such average cannot serve as the prescription for an unlabelled comparison.

\subsection{An exact invariant choice}

For $1\le j\le m$ let $s_j(c)$ be the sum of the $j$ smallest entries of $c$, with ties counted by multiplicity. Choose $c$ by lexicographically maximizing
\begin{equation}\label{lex}
                     (s_1(c),\ldots,s_m(c))
                       \quad\text{over } \mathcal K.
\end{equation}
Each $s_j$ is a minimum of linear functions. We implement the choice by linear optimization on the single lifted polytope
\begin{equation}\label{lifted}
 \begin{aligned}
 &c\in\mathcal K,\qquad 0\le z_j\le km,\\
 &z_j\le c(J)\quad
        (J\subseteq[m],\ |J|=j,\ 1\le j\le m).
 \end{aligned}
\end{equation}

\begin{proposition}\label{choose}
The choice \eqref{lex} gives a unique vector. It is computable exactly in deterministic polynomial time. Permuting list entries leaves it unchanged. Permuting coordinates permutes it accordingly. It is invariant under a nonsingular change of row basis at each matrix and any nonzero rescaling of its columns.
\end{proposition}

\begin{proof}
Maximize the $z_j$ successively, retaining each successive maximizing face. On the last face $z_j=s_j(c)$ for all $j$, since an increase up to this value would have been possible at its own step. Therefore the sorted entries of $c$ are fixed by successive differences. The projection of the last face to $c$ is convex. Two distinct vectors with the same sorted entries would have the same squared norm, and their midpoint would have strictly smaller squared norm. This contradicts the fixed sorted entries. The asserted invariance follows since all the operations on the basis polytopes commute with relabelling and the choice is unique.

For complexity, the descriptions \eqref{baseform} and \eqref{core} use coefficients in $\{0,\pm1\}$ and right sides of the form $b(J)$ or $b(J)\pm\delta$ before clearing denominators. All rows of \eqref{lifted} can thus be made integral with entries and right sides bounded by
\[
                       H=2m^2(km+1).
\]
A vertex in $2m$ variables has numerator and denominator bounds $(2m)!H^{2m}$ by the active-row determinant argument. The separation oracle checks \eqref{baseform} on each indicated translate and sorts the query entries to check the $z$ inequalities. Apply the strong separation to optimization theorem for well-described rational polyhedra \cite[Chapter~6]{GLS}. The oracle can be restricted to a maximizing face by checking the additional equalities at each subsequent query. Every successive optimal value occurs at an original vertex, since every face obtained is a face of \eqref{lifted}. Hence the equality coefficients needed throughout have the single polynomial bit bound just given. This use of strong optimization allows lower-dimensional polytopes, including a singleton. The final vector is rational and the procedure takes $m$ optimizations.
\end{proof}

We will need a numerical consequence that would not follow from mere membership in the relative interior. For $t\in L$ choose a coordinate of maximum absolute value. Its component has sum zero, so within that component there are two coordinates whose difference is at least $\norm{t}_\infty$. Equation~\eqref{core} gives
\begin{equation}\label{spread}
            \max_{x\in\cP}(x-c)\cdot t
                    \ \ge\ \delta\norm{t}_\infty .
\end{equation}
For $t=0$ this still holds. The choice construction costs more than choosing equal entries on each component, but equality on components could violate individual rank inequalities even when there is a single component.

\section{Balancing the tuple of subspaces}\label{balance}

For $t\in\R^m$ put $D_t=\diag(e^{t_i/2})$ and
\[
 B_a(t)=A_aD_t,\qquad M_a(t)=B_a(t)B_a(t)^\T,\qquad
 P_a(t)=B_a(t)^\T M_a(t)^{-1}B_a(t).
\]
Thus $P_a(t)$ projects onto $D_tS_a$. A rank-zero summand contributes the zero projector and determinant one. In formulas with positive rank, $M_a(t)$ is positive definite because $D_t$ is invertible and $A_a$ has independent rows. The unscaled projector in \eqref{uno} is $P_a(0)$.

\subsection{The log determinant}

Use the exact $c$ from Proposition~\ref{choose} and define
\begin{equation}\label{fun}
              f(t)=\sum_{a=1}^k\log\det M_a(t)-c\cdot t.
\end{equation}
All logarithms without indicated base are natural. For $I\in\mi_a$ put $w_{a,I}=\det((A_a)_I)^2$. Cauchy--Binet gives
\begin{equation}\label{Z}
       Z_a(t)=\det M_a(t)
              =\sum_{I\in\mi_a} w_{a,I}\exp(v_I\cdot t).
\end{equation}
One can view $\log Z_a$ as a log partition function on the finite set of bases. Give $I$ probability
\[
        p_{a,I}(t)=w_{a,I}\exp(v_I\cdot t)/Z_a(t).
\]
These are projection determinantal measures \cite{Lyons,HKPV}. We use only the displayed formula and elementary identities for determinants.

\begin{lemma}\label{hessian}
The function $f$ is convex, is constant on cosets of $L^\perp$, and is strictly convex on $L$ when $\dim L>0$. Its gradient is
\begin{equation}\label{grad}
   \partial_i f(t)=\sum_a (P_a(t))_{ii}-c_i.
\end{equation}
In particular $\norm{\nabla f(t)}_2\le k\sqrt m$ throughout $\R^m$.
\end{lemma}

\begin{proof}
Differentiating \eqref{Z} gives the mean of $v_I$ as the gradient of $\log Z_a$ and its covariance matrix as the Hessian. Every basis has positive probability. The Hessian of $f$ in a direction $u$ therefore vanishes exactly when $v_I\cdot u$ is constant within every summand, equivalently when $u\in L^\perp$. For such $u$, the sum of those constants is $c\cdot u$ since $c\in\cP$. Translation by $u$ thus leaves $f$ unchanged. Positive definiteness of the restricted Hessian gives strict convexity on $L$.

For a direct matrix expression, let $a_i$ temporarily stand for column $i$ of $A_a$. The $i$th derivative of $M_a(t)$ is $e^{t_i}a_i a_i^\T$. Taking the trace after multiplication by $M_a(t)^{-1}$ gives $e^{t_i}a_i^\T M_a(t)^{-1}a_i$, precisely the $i$th diagonal entry of $P_a(t)$. Each such diagonal lies between zero and one and $0\le c_i\le k$, proving the bound.
\end{proof}

\begin{proposition}\label{optim}
Define the integers
\begin{equation}\label{R}
        H_0=k\bigl(m+2m(h+m)\bigr),\qquad
        R=2m^2 H_0+2.
\end{equation}
There is a unique minimizer $t_*$ in $L$. All minimizers are $t_*+L^\perp$, and $\norm{t_*}_\infty\le R-2$. At any minimizer the sum of projector diagonals is exactly $c$.
\end{proposition}

\begin{proof}
With the integer row matrices each $w_{a,I}\ge1$. Retaining one maximizing term of each $Z_a$ and using \eqref{spread} gives
\[
               f(t)\ge \max_{x\in\cP}(x-c)\cdot t
                      \ge\delta\norm{t}_\infty \qquad(t\in L).
\]
At zero the Gram determinant bound gives $f(0)\le k\log G\le H_0$. The sublevel through zero in $L$ is closed and bounded. It has a minimizer, unique by Lemma~\ref{hessian} when $L$ is nonzero. For $L=0$ the only choice there is zero. Translation invariance gives the full solution set. The bound on the minimizing norm follows by division by $\delta$, and vanishing of the full gradient gives the diagonal assertion.
\end{proof}

The subtraction of $c\cdot t$ in \eqref{fun} is important for systems. There need be no invariant prescription for the individual diagonals that can be attained by a common diagonal matrix. At the minimizer each summand supplies its own contribution to the total.

\subsection{Independence of choices}

Let $P_a^*=P_a(t_*)$. Translating $t_*$ by an element of $L^\perp$ multiplies the coordinates by constants on the components in Lemma~\ref{intrinsic}. Such a diagonal preserves every $S_a$ and commutes with $D_{t_*}$, so each $P_a^*$ is independent of the choice of minimizer. We call these the balanced projectors.

\begin{theorem}\label{equiv}
For any fixed pair of permutations of coordinates and list entries, \eqref{action} holds for some positive diagonal if and only if
\begin{equation}\label{permProj}
                  (P'_{\sigma(a)})^*=\Pi P_a^*\Pi^\T
                       \qquad\text{for every }a .
\end{equation}
This equivalence is over the reals.
\end{theorem}

\begin{proof}
A left multiplication of $A_a$ by an invertible matrix changes $f$ by the constant twice the logarithm of the absolute value of its determinant. It does not change any scaled row space. For simultaneous column scaling by a positive diagonal $D=\diag(d)$ write $u_i=2\log d_i$. The new objective is $f(t+u)+c\cdot u$. This follows directly from $DD_t=D_{t+u}$ and invariance of $c$. The new projectors at $t$ are the old ones at $t+u$. In both cases the balanced projectors agree. Relabelling has the asserted effect by Proposition~\ref{choose}, since a coordinate permutation is orthogonal.

Conversely align the target using both permutations. Equality of the balanced projectors implies equality of their images, so
\[
                 D_{t_*}S_a=D_{t'_*}S'_a
\]
in aligned coordinates. Taking $D=D_{t'_*}^{-1}D_{t_*}$ works simultaneously for all entries.
\end{proof}

The theorem says nothing about deciding equality of two entries of balanced projectors. In fact irrational entries occur even for small integer systems. Only equality of two \emph{entire} aligned tuples is required. We now obtain a quantitative substitute for this equality test.

\section{Two estimates for exact comparison}\label{estimates}

We use the Frobenius norm $\norm{U}_F^2=\tr(UU^\T)$ and the operator norm for Euclidean spaces. For a tuple we sum squared Frobenius norms. For individual entries we use absolute error.

\subsection{From objective error to angles}

Take two parameters $s,t$. For a positive rank $r_a$ introduce the orthonormal row frame
\[
                    U_a(t)=M_a(t)^{-1/2}B_a(t).
\]
It has $U_a(t)U_a(t)^\T=I$ and $U_a(t)^\T U_a(t)=P_a(t)$. The symmetric inverse square root is used only in the proof. The square submatrix product of two such frames satisfies
\begin{align}
 \det(U_a(t)U_a(s)^\T)
 &=\frac{Z_a((s+t)/2)}
           {\sqrt{Z_a(s)Z_a(t)}} \label{cross}\\
 &=\sum_{I\in\mi_a}\sqrt{p_{a,I}(s)p_{a,I}(t)}.\nonumber
\end{align}
For \eqref{cross}, multiply out the cross Gram matrix using $D_tD_s=\diag(e^{(s_i+t_i)/2})$ and take determinants. Alternatively, all maximal minors of $U_a(t)$ have fixed signs as $t$ varies. Their magnitudes are the square roots of the probabilities in \eqref{Z}. Cauchy--Binet then gives the last expression. There is no orientation choice for the two row frames relative to one another.

\begin{proposition}\label{principal}
For all $s,t$ one has
\begin{equation}\label{Jensen}
 \sum_a\norm{P_a(s)-P_a(t)}_F^2
       \le 2\bigl(f(s)+f(t)-2f((s+t)/2)\bigr).
\end{equation}
In particular \eqref{introerror} holds.
\end{proposition}

\begin{proof}
The singular values $\lambda_j$ of $U_a(t)U_a(s)^\T$ are at most one since the frames have operator norm one. By \eqref{cross} all are positive. The projector identities give
\begin{align*}
 \norm{P_a(s)-P_a(t)}_F^2
     &=2r_a-2\tr(P_a(s)P_a(t))\\
     &=2\sum_{j=1}^{r_a}(1-\lambda_j^2)\\
     &\le -4\sum_{j=1}^{r_a}\log\lambda_j .
\end{align*}
Here $1-x\le-\log x$ for $x>0$. The sum of logarithms is the log determinant in \eqref{cross}. Sum over $a$ and use cancellation of the linear part of \eqref{fun} in the midpoint difference. This proves \eqref{Jensen}. Taking $s=t_*$ gives \eqref{introerror} because the value at the midpoint is at least $f(t_*)$.
\end{proof}

This estimate is uniform even when the second derivative of $f$ has a large kernel. It also yields a certificate for any supplied scale vector in the box without requiring the minimum value as input.

\begin{corollary}\label{cert}
For $\norm{t}_\infty\le R$,
\[
       \sum_a\norm{P_a(t)-P_a^*}_F^2
                    \le 4R \norm{\nabla f(t)}_1 .
\]
\end{corollary}
\begin{proof}
Convexity bounds the objective difference by $\nabla f(t)\cdot(t-t_*)$, and each coordinate difference is at most $2R$. Apply Proposition~\ref{principal}.
\end{proof}

\subsection{From false alignments to a discrepancy}

For an aligned pair of lists let
\[
             \Delta=\max_{a,i,j}|(P_a^*-(P'_a)^*)_{ij}|.
\]
The dimensions are assumed to match. Both minimizing parameters are chosen in the box of Proposition~\ref{optim} with the same $R$, using the larger of the two input height bounds. These choices need not be known to us.

\begin{proposition}\label{uniformgap}
If there is no common positive diagonal for the aligned lists, then
\begin{equation}\label{gdef}
              \Delta\ge g=\gamma\,2^{-4R}/m.
\end{equation}
The number $g$ is positive rational with polynomial binary length and can be used for every alignment at once.
\end{proposition}

\begin{proof}
Write $D=D_{t_*}$ and $E=D_{t'_*}$. The norms of $D,E,D^{-1},E^{-1}$ are all at most $e^{R/2}$. The map $DP_a$ has image in the first balanced space, and $E^{-1}(P'_a)^*$ has image in the second unscaled space. Thus
\begin{align*}
 (I-P'_a)E^{-1}DP_a
    &=(I-P'_a)E^{-1}\bigl(P_a^*-(P'_a)^*\bigr)DP_a .
\end{align*}
Taking operator norms gives an upper bound $e^R m\Delta$, since the norm of the difference of the two projectors is at most its Frobenius norm, at most $m\Delta$. Each diagonal entry of $E^{-1}D$ is at least $e^{-R}$. Use $e^R E^{-1}D$ in \eqref{resid}. Each individual residual entry is bounded by the operator norm of the corresponding matrix, giving
\[
                         \gamma\le\rho\le e^{2R}m\Delta .
\]
Since $e^{2R}\le 2^{4R}$ and $R$ is an integer of polynomial value, \eqref{gdef} follows.
\end{proof}

Notice two different uses of scale here. The original rational data give the lower bound on $\rho$. The bound on the parameters controls the cost of moving an approximate equality back to those rational coordinates. Trying to use the Gram determinants of the balanced matrices in the linear program would lose its rational size bound.

\subsection{A finite tolerance for one graph comparison}

Put
\begin{equation}\label{accuracy}
       N=km^2,\qquad
       \xi=\frac{g}{100N},\qquad
       \eta=\frac{\xi^2}{8}.
\end{equation}
The two tuples have $2N$ entries in all, counting symmetric pairs twice. If an approximate optimizer has objective error at most $\eta$, then by \eqref{introerror} each projector entry has error at most $\xi/2$ from optimizing. Evaluating each entry at that optimizer to error at most $\xi/2$ leaves total error at most $\xi$. These numbers can be replaced by smaller dyadic tolerances. Their reciprocal logarithms are polynomially bounded.

The following elementary device will be used with these tolerances. It also applies in settings where no lower bound on the difference of two unequal entries of a single invariant is available.

\begin{lemma}[Joint colouring]\label{colour}
Pool two tables of $N$ real numbers each, represented by rational approximations with absolute error at most $\xi$. Join two occurrences when their approximations differ by at most $2\xi$. Give the connected components distinct colours. Equal true values have the same colour. True values with the same colour differ by at most $4N\xi$.
\end{lemma}

\begin{proof}
The triangle inequality gives an edge between any two occurrences of the same true value. A shortest path within a component has at most $2N-1$ edges. The approximations differ by at most $(2N-1)2\xi$, and restoring the two endpoint errors adds at most $2\xi$.
\end{proof}

\begin{corollary}\label{tablecol}
Under the tolerances \eqref{accuracy}, a dimension-compatible alignment preserves the entire table of joint colours if and only if it is realizable by a common positive diagonal.
\end{corollary}

\begin{proof}
A realizable alignment matches equal entries by Theorem~\ref{equiv}. Conversely a colour match makes $\Delta\le4N\xi<g$. Proposition~\ref{uniformgap} rules out every false alignment.
\end{proof}

The lemma deliberately permits the merging of close but unequal entries. Such a merger is harmless even when an entry is exactly on a prescribed rounding grid. A further advantage is that rational approximations for the two lists need not be produced by equivariant numerical routines.

\section{Computing the projectors with rational arithmetic}\label{precision}

The tolerance in \eqref{accuracy} can be exponentially small. An iteration bound polynomial in $1/\eta$ would not suffice. We give explicit oracle estimates and a rounded central-cut procedure. The underlying ellipsoid method is classical \cite{Kha,GLS,GLS81}. We detail the procedure so that neither a real arithmetic oracle nor a convention about weak optimization at the boundary of a convex set is needed.

\subsection{A value, gradient and matrix oracle}

The following observation avoids a potentially large estimate based on inversion near a small eigenvalue. Approximate the \emph{positive scales} to small relative error, retaining the rational input matrix exactly. The determinant is a positive sum in those scales, and the midpoint argument controls the change in the projectors.

\begin{lemma}\label{value}
Given rational $t\in[-R,R]^m$ and $0<\varepsilon<1$ rational, there is a deterministic procedure of bit cost polynomial in the input length, the length of $t,\varepsilon$, $R$ and $\log(1/\varepsilon)$ which returns rational approximations to $f(t)$, all its gradient coordinates and all entries of all $P_a(t)$, each to absolute error at most $\varepsilon$. Each approximating projector may be taken to be an exact symmetric rational projector.
\end{lemma}

\begin{proof}
Set
\[
                   \alpha=\frac{\varepsilon^2}{128 k^2m}.
\]
Find positive rational $q_i$ with
\begin{equation}\label{relative}
                 |q_i e^{-t_i/2}-1|\le\alpha.
\end{equation}
For an explicit construction, $e^{t_i/2}\ge2^{-R}$, so an absolute accuracy $\alpha 2^{-R}$ is sufficient. Truncate the Taylor series for $e^x$ before the term of degree $p$, where $x=t_i/2$ and
\[
  p\ge 8(R+1)+2\lceil\ltwo(1/\alpha)\rceil+4.
\]
The remainder is at most $e^{R/2}(R/2)^p/p!$. The inequality $p!\ge(p/e)^p$ follows by integrating $\log x$ from 1 to $p$. Thus the error is at most $2^R 2^{-p}$, which suffices. Rational evaluation uses polynomial bit length. For example a common denominator is $p!$ times the $p$th power of a denominator of $x$.

Define $s_i=2\log q_i$ only for analysis. Then $\norm{s-t}_\infty\le4\alpha$ since $|\log(1+y)|\le2|y|$ for $|y|\le1/2$. By Lemma~\ref{hessian}, $f$ is $km$-Lipschitz in the infinity norm. In \eqref{Jensen}, bound the two differences from the midpoint separately. This gives
\begin{equation}\label{relerr}
 \begin{aligned}
   |f(s)-f(t)|&\le 4km\alpha,\\
   \sum_a\norm{P_a(s)-P_a(t)}_F^2&\le 8km\alpha .
 \end{aligned}
\end{equation}
Every projector entry thus moves by at most $\varepsilon/4$, and Cauchy--Schwarz on the sum of diagonals bounds each gradient error by
\[
                    \sqrt{8 k^2m\alpha}=\varepsilon/4 .
\]
Compute the projectors at $s$ exactly using $A_a\diag(q_i)$ and \eqref{uno}. Their Gram matrices are nonsingular. Clearing denominators and using determinant bounds, every minor and every entry of the inverses has polynomial bit length. Rational Gaussian elimination with reduction of fractions computes them in polynomial time, as is also seen from the ratios of minors in successive Schur complements \cite{Bareiss,Sch}.

For the objective use the rational Gram determinants just computed and the term $-c\cdot t$ exactly. Replacing $\log Z_a(t)$ by $\log Z_a(s)$ contributes at most $4m\alpha$ per summand by \eqref{Z}. To compute the logarithm of a positive rational $x$, shift by a binary exponent to write $x=2^j y$, $1\le y<2$. With $v=(y-1)/(y+1)$ use
\begin{equation}\label{series}
 \log y = 2\sum_{\ell=0}^{p-1}\frac{v^{2\ell+1}}{2\ell+1}
              +\mathcal R_p,\qquad
 |\mathcal R_p|\le \frac{2(1/3)^{2p+1}}{1-1/9}.
\end{equation}
The same bound gives $\log 2$ by $v=1/3$. Choose $p$ so that the right side is at most $\varepsilon/(4k(1+|j|))$. The exponent $|j|$ is bounded by the bit length of $x$ up to an additive constant. Both the number of terms and the bit lengths are polynomial. The logarithm errors sum to at most $\varepsilon/4$. Together with $4km\alpha$ this is below $\varepsilon$.
\end{proof}

The proof uses rational Gram computations on columns that have been scaled together entry by entry within each column. Perturbing the matrix entries independently could destroy exact dependencies. An alternative bound working in a neighbourhood of the full matrix would have to account for the smallest nonzero minors.

\subsection{Locating a small sublevel set}

For the next argument suppose $m\ge2$ and $0<\eta<1$. Use $L_0=km$ as a Euclidean Lipschitz bound for $f$. The minimizing point $t_*$ in Proposition~\ref{optim} has distance at least two from every side of the box. Set
\begin{equation}\label{ball}
       \rho_0=\frac{\eta}{8L_0},\quad
       \mathcal B_0=\{x:\norm{x-t_*}_2\le\rho_0\},\quad
       R_0=mR .
\end{equation}
Every point of $\mathcal B_0$ is in the box and has objective value at most $f(t_*)+\eta/8$. The ball of radius $R_0$ centred at zero contains the entire box.

Suppose $u$ is the centre of our current ellipsoid. If $u$ lies outside the box, choose a coordinate separating it and use the central halfspace through $u$ containing the box. Otherwise record $u$ as a candidate, compute $f(u)$ to within $\eta/16$, and compute a rational gradient approximation $a$ with
\[
           \norm{a-\nabla f(u)}_\infty
                     \le \frac{\eta}{32mR}.
\]
If $a=0$, stop and output $u$. If $a\ne0$, use the central cut
\[
                          a^\T(x-u)\le0 .
\]
The vector $a$ need not be an exact subgradient.

\begin{lemma}\label{central}
If $u$ is in the box and $f(u)>f(t_*)+\eta/2$, the vector $a$ is nonzero and the cut retains the whole of $\mathcal B_0$.
\end{lemma}

\begin{proof}
For $x\in\mathcal B_0$, convexity gives
\[
 \nabla f(u)\cdot(x-u)\le f(x)-f(u)<-3\eta/8.
\]
Replacing the gradient by $a$ costs at most $2mR\cdot\eta/(32mR)=\eta/16$. The resulting strict inequality proves both assertions.
\end{proof}

Hence it suffices to shrink the ellipsoid below the volume of $\mathcal B_0$. Unless a good candidate has already appeared, every cut preserves that ball. If the procedure runs for the full number of steps, select the candidate having the smallest approximate value. It costs at most $\eta/8$ in true objective beyond the best candidate. The first centre is zero, so at least one candidate is recorded.

\subsection{Rational central cuts}

For a positive definite symmetric matrix $Q$ use the convention
\[
       E(u,Q)=\{u+Q^{1/2}y : \norm y_2\le1\}.
\]
The square root here is only a description of the set. For a nonzero rational normal $a$, write $v=Qa$, $b=a^\T Qa>0$. The usual unrounded update is
\begin{equation}\label{update}
 \begin{aligned}
 \bar u&=u-\frac{v}{(m+1)\sqrt b},\\
 \bar Q&=\frac{m^2}{m^2-1}
        \left(Q-\frac{2}{m+1}\frac{vv^\T}{b}\right).
 \end{aligned}
\end{equation}
We verify the volume and enclosure estimates needed for rounding. In the unit ball coordinates rotate the normal to the first axis. The new centre is $-e_1/(m+1)$ and the semiaxes are $m/(m+1)$ along the first axis and $m/\sqrt{m^2-1}$ along all others. For $-1\le y_1\le0$ and $\norm y_2\le1$, the new squared ellipsoidal coordinate length is at most
\[
 \frac{((m+1)y_1+1)^2+(m^2-1)(1-y_1^2)}{m^2}
       = 1+\frac{2(m+1)}{m^2}y_1(y_1+1)\le1 .
\]
Thus the update encloses the retained half. In positive semidefinite order,
\begin{equation}\label{qbound}
             \frac49Q\preceq\bar Q\preceq\frac43Q.
\end{equation}
The logarithm of the volume ratio is
\begin{align*}
 -\log(1+1/m)+\frac{m-1}{2}\log(1+1/(m^2-1))
 &\le -\frac1{m+1}+\frac1{2(m+1)}\\
 &=-\frac{1}{2(m+1)} .
\end{align*}

Fix the total number of cuts
\begin{equation}\label{numcuts}
      T=8m(m+1)\left(1+\left\lceil\ltwo(R_0/\rho_0)\right\rceil\right)
\end{equation}
and define
\[
             l=4^{-(T+1)},\qquad \theta=\frac1{100m^2}.
\]
Choose one dyadic mesh $\mu>0$ with $\mu\le\theta l/(4m)$, taking the largest power of two meeting the bound. Initialize $Q=R_0^2 I$. Each update will ensure $\bar Q\succeq l I$ by \eqref{qbound} and induction, since the rounding only increases the shape matrix in that order.

Round each symmetric pair of entries of $\bar Q$ to a common multiple of $\mu$ with error at most $\mu$ and call the result $Q_1$. Round the entries of $\bar u$ to within $\mu$ on the same mesh, obtaining $u_1$. Use
\begin{equation}\label{round}
      u_{\rm new}=u_1,\qquad
      Q_{\rm new}=(1+\theta)^2(Q_1+m\mu I).
\end{equation}

\begin{lemma}\label{rounding}
Each rounded update encloses the retained half of $E(u,Q)$. Its volume ratio is at most $\exp(-1/(4(m+1)))$. All rational data required for the first $T$ updates can be computed with polynomial bit cost in $m,k,h$ and the input and accuracy lengths.
\end{lemma}

\begin{proof}
The matrix rounding error in operator norm is at most $m\mu$. Hence
\[
 \bar Q\preceq Q_1+m\mu I
              \preceq \bar Q+2m\mu I
              \preceq(1+\theta)\bar Q.
\]
The centre error in the norm from $(Q_1+m\mu I)^{-1}$ is at most $\sqrt m\,\mu/\sqrt l\le\theta$. The triangle inequality proves enclosure by \eqref{round}. The extra volume factor over the exact update is at most $(1+\theta)^{3m/2}$. Its logarithm is at most $3/(200m)\le 1/(4(m+1))$, which proves the stated decrease.

For bit size, the largest eigenvalue of the shape matrix grows by a factor at most four at each step by \eqref{qbound} and \eqref{round}. Consequently $\norm Q_{\op}\le4^T R_0^2$. For the centre shift, $\norm{Qa}_2/\sqrt{a^\T Qa}\le\sqrt{\norm Q_{\op}}$. Thus every stored centre has norm bounded by $T(2^T R_0+\sqrt m\,\mu)$. The mesh uses $O(T+\log m)$ fractional bits, and the fixed multiplier $(1+\theta)^2$ adds $O(\log m)$ bits. These bounds apply anew after each rounding.

Given the rounded centre, a coordinate cut has a unit coordinate normal, and any other normal comes from Lemma~\ref{value} with those polynomial input sizes. Thus \eqref{update} up to its one square root involves only a polynomial number of bounded-length operations of matrix-vector multiplication, inner product and rational division. In particular $b$ is a positive rational of polynomial bit length. One can locate each entry of $\bar u$ between adjacent mesh points by binary search. Comparisons of $v_i/((m+1)\sqrt b)$ with a rational are exact by first comparing signs and then squaring the magnitudes. The centre bounds give endpoints with polynomial binary length. We never feed the unrounded data from one update into the next. Finally $T$ itself has polynomial value by \eqref{ball} and \eqref{numcuts}.
\end{proof}

\begin{theorem}\label{approx}
For any $0<\xi<1$ given as a rational, approximations to all balanced projector entries with absolute error at most $\xi$ can be computed in deterministic time polynomial in the bit lengths of the input and of $\xi$.
\end{theorem}

\begin{proof}
When $m=1$ each subspace is zero or the whole line and the original projectors work. When $m\ge2$ apply the procedure with $\eta=\xi^2/8$. Unless a candidate of error at most $\eta/2$ occurs, every cut retains $\mathcal B_0$ by Lemma~\ref{central}. But the volume ratio after $T$ cuts is at most
\[
          \exp\bigl(-T/(4(m+1))\bigr)
               <(\rho_0/R_0)^m ,
\]
contradicting this containment. A zero approximate normal at an in-box point also certifies a candidate of error at most $\eta/2$. The choice by approximate value therefore achieves error at most $\eta$. Invoke Proposition~\ref{principal} and evaluate each projector by Lemma~\ref{value} to error at most $\xi/2$. The running time follows from Proposition~\ref{choose} and Lemma~\ref{rounding}.
\end{proof}

Only the exact polyhedral step in Proposition~\ref{choose} requires optimization over an implicitly described lower-dimensional set. In the smooth step the minimizer may lie on an affine family of arbitrarily large dimension. The ball in \eqref{ball} is still full dimensional in the original coordinates, which is why the volume argument applies without projecting to $L$.

\section{One pair of ordinary graphs}\label{graphs}

\subsection{Preserving the two permutations}

We recall a graph encoding that avoids introducing extra automorphisms. Consider a finite structure with explicitly listed elements and colours, and relations given by sets of ordered tuples of bounded arity. One may use many relations if the description is explicit. An isomorphism is a colour-preserving element bijection carrying each relation onto its counterpart. If a record must itself be permuted, give it an element of its own sort.

\begin{lemma}\label{encode}
A pair of such structures can be converted, in polynomial time, to two simple uncoloured graphs. Restriction to the element vertices gives a bijection from graph isomorphisms to structure isomorphisms, compatible with composition for a common encoding.
\end{lemma}

\begin{proof}
Give each element a vertex of its indicated colour. For every tuple of each relation insert a vertex whose colour names the relation. For each position of the tuple introduce a distinct vertex whose colour names that position, connecting it to the tuple vertex and the appropriate element. These three types of colours are disjoint. The separate position vertices handle repeated arguments. An isomorphism determines the images of the tuple vertices from the element map, since there is only one tuple for any specified ordered list and relation. The position vertices are then forced. Conversely any structure isomorphism gives this unique extension.

To remove colours, assign distinct integers $s\ge4$ to the colours used over the pair, using consecutive values. For each vertex attach five auxiliary graphs by separate bridges. Within each auxiliary graph two end vertices are joined by three internally disjoint paths of lengths $2,3,s'$. Attach the bridge at one of the two ends. Use five different lengths $s'$ associated to the colour, for instance $5s,\ldots,5s+4$. Thus the length sets for distinct colours are disjoint.

The vertices before attachment are exactly the vertices of degree at least five. On deleting them, the connected components are the auxiliary graphs with their bridge roots identifiable from the original incidences. The root singles out one end. The three lengths are distinct, which forces the entire rooted graph once its image is specified. Each group of five components on a vertex has no repetitions of the same rooted type. Hence the uncoloured graph introduces neither new permutations of the earlier vertices nor a kernel on restriction. The size is polynomial in the number of vertices and colours.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[dot/.style={circle,fill=ink,inner sep=1.8pt},thin,
 line cap=round,scale=.93]
\node[dot,label=left:{$v$}] (v) at (-2,0) {};
\node[dot,label=above left:{\small root}] (r) at (0,0) {};
\node[dot] (t) at (4,0) {};
\draw[very thick,sea] (v)--(r);
\draw[ink] (r)--(2,1) node[dot]{} --(t);
\draw[ink] (r)--(1.33,0) node[dot]{} --(2.67,0) node[dot]{} --(t);
\draw[ink] (r)--(.6,-.8) node[dot]{} --(1.33,-1.2) node[dot]{}
 --(2,-1.35) node[dot]{} --(2.67,-1.2) node[dot]{}
 --(3.4,-.8) node[dot]{} --(t);
\node[right,sea] at (4.25,0) {\small lengths $2,3,6$};
\end{tikzpicture}
\caption{A rooted attachment, shown with the long path of length six. The bridge specifies one end, and lengths distinguish the three paths. Any disjoint choices of five long lengths per colour suffice.}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{systems}]
The two element sorts are the coordinates $i$ and the list entries $a$. Retain all given colours and add the dimension $r_a$ to each list colour. Compute the numbers \eqref{constants}, \eqref{R}, \eqref{gamma}, \eqref{gdef} and \eqref{accuracy} using common input bounds. Independently for each list compute the rational approximations of Theorem~\ref{approx}. Use Lemma~\ref{colour} on both tables. For each resulting colour $b$ use a ternary relation containing the ordered triples
\[
                 (a,i,j)\quad\text{whose entry has colour }b.
\]
With all $km^2$ triples present once, isomorphisms of the two structures are exactly the pairs of permutations matching all colours. Corollary~\ref{tablecol} proves that they are precisely the pairs in \eqref{action}. Apply Lemma~\ref{encode} to get a bijection on isomorphisms. The bit and graph sizes are polynomial. Recovery of $D$ follows from Lemma~\ref{forest} or Proposition~\ref{gapLP}. In the exceptional case of an empty list or an empty coordinate set, retain just the two coloured sorts. Then no numerical test is needed.
\end{proof}

\begin{remark}
The construction also allows extra relations of fixed arity on the coordinates and list entries, with the condition that the same permutations must preserve them. They are included as separate relations in Lemma~\ref{encode}. In particular one can couple actions on several disjoint copies of an index set by a binary matching relation. The only real unknowns in Theorem~\ref{systems} remain the diagonal entries.
\end{remark}

\subsection{Positive rays and projective points}

A positive ray is represented by a nonzero column $x$ modulo $x\mapsto d x$ for $d>0$. We keep an occurrence for every element of a list even when there are coincidences.

\begin{corollary}\label{rays}
For two spanning lists of rational positive rays, the permutations induced by linear equivalences of the lists are exactly the restrictions of the isomorphisms of one pair of polynomial-size ordinary graphs. These restrictions are bijective. A rational linear representative of polynomial bit length can be recovered from any permitted permutation.
\end{corollary}

\begin{proof}
Put the chosen representatives into matrices $A,A'$ of full row rank. After matching the columns by a proposed permutation, let the target in that order be $\widetilde A'$. The desired equation is
\begin{equation}\label{TAD}
                     T A=\widetilde A' D_0
\end{equation}
with $T$ invertible and $D_0$ positive diagonal. This holds exactly when
$\row(\widetilde A')=D\row(A)$ for $D=D_0^{-1}$. Use Theorem~\ref{systems} with a singleton list. For a successful match recover $D$ and put
\[
                   T=\widetilde A'_I(D_0)_I A_I^{-1}
\]
on any pivot set $I$ of $A$, where $(D_0)_I$ restricts the diagonal. The row space condition guarantees the remaining columns agree. The rational bounds follow from the determinant formulas for $A_I^{-1}$.
\end{proof}

For nonspanning lists in specified spaces one first compares dimensions of the ambient spaces and of the spans. The theorem applies inside the spans. A span isomorphism extends by taking any rational bases completing the two span bases and matching the additional vectors. If only the spans are part of the problem, the ambient dimensions are irrelevant.

Unoriented projective points allow both signs of each representative. Replace a point by the two occurrences $x,-x$ of positive rays, with a relation marking them as one pair. The equivalence of point configurations now reduces to the positive-ray comparison. Given a realizing transformation on the points there is a matching on the signed occurrences, and each such matching respecting the pairs induces a point permutation. There can be several lifts of a point permutation. For example the identity and minus the identity act in the same way on points but differently on every signed pair. We make no claim of a bijection of these two sets of permutations.

\section{Bounded polytopes}\label{bounded}

\subsection{Obtaining an irredundant input}

We specify the preprocessing because the permutation sets in Theorem~\ref{main} refer to intrinsic vertices or facets. Redundant rows and repeated points can carry arbitrary additional symmetries of a description. We do not assign these to a polytope.

For a V-description, choose a listed point as origin and take a maximal independent subset of differences to obtain rational affine coordinates. Remove duplicates. A point is redundant precisely when it is a convex combination of the other points. These tests are rational feasibility problems of polynomial size. Removing all nonvertices leaves exactly the vertex set, since a finite convex hull is the convex hull of its extreme points.

For an H-description, feasibility is decided by rational linear programming. Boundedness of a feasible polyhedron can be checked by optimizing every coordinate in both directions. To find its affine hull, test which inequalities are always tight by maximizing each slack. The common equalities define an affine space $U$ containing the polyhedron. For each other inequality take a feasible point at which that inequality is strict. The average of those points is strict in every remaining inequality simultaneously. If the remaining list is empty any feasible point will do. Thus a relatively open neighbourhood in $U$ is feasible, proving that $U$ is the hull.

Find rational affine coordinates in $U$ by elimination, substitute and discard constant inequalities. Remove redundant inequalities one at a time by testing whether the other inequalities imply each proposed row. If the slack of that row is unbounded below on the remaining system, or has a negative minimum, retain the row. Otherwise discard it. A witness to nonredundancy survives the subsequent deletion of other rows. In positive relative dimension every remaining inequality defines a facet. Indeed a segment from an interior point to a point violating just this row crosses its hyperplane with all other rows strict. Conversely the relative interior of a facet cannot be covered by a finite union of proper hyperplane sections therein, so one of the defining rows must support it.

All these operations have polynomial bit cost \cite{GLS,Sch,Zie}. In particular the change of affine coordinates can be made once by solving the simultaneous equalities or selecting original point differences. The redundancy tests delete rows rather than repeatedly substituting newly optimized coefficients. A mismatch of dimensions or of the relevant intrinsic list lengths yields a fixed nonisomorphic graph pair. When both polytopes are singletons there is one map of their hulls, and we can output two identical one-vertex graphs.

\subsection{The homogeneous cone}

Let $P$ be full dimensional and bounded in $\R^d$, $d\ge1$. In $V=\R^d\times\R$ use the height functional $\ell(x,t)=t$. Define
\begin{equation}\label{homog}
               K(P)=\{\lambda(x,1):x\in P,\ \lambda\ge0\}.
\end{equation}
It is a closed, pointed, full-dimensional polyhedral cone. Its extreme rays are exactly those through $(v,1)$ for vertices $v$. This follows by dividing a nontrivial sum on a positive-height ray by the total height. The two summands then give a convex decomposition of the height-one point.

\begin{lemma}\label{coneprojective}
Projectivities taking $P$ onto $P'$ correspond to invertible linear maps $T$ with $TK(P)=K(P')$, modulo multiplication by a common positive scalar. The affine equivalences are the ones for which in addition
\begin{equation}\label{height}
                          \ell' T=\lambda\ell
                     \quad\text{for some }\lambda>0.
\end{equation}
\end{lemma}

\begin{proof}
For a projectivity with representative $T$, the height $\ell'T(x,1)$ has no zero on $P$. By connectedness it has constant sign. Choose the sign of $T$ so this height is positive. Equation~\eqref{fraction} and surjectivity then give equality of cones. Conversely $\ell'$ is positive on every nonzero point of $K(P')$. A cone isomorphism therefore defines the required projectivity by normalization. Two representatives of the same projectivity differ by a scalar, positive after this sign choice. Even if maps are compared just on $P$, their equality there implies equality in projective space since $P$ contains an open set. Indeed proportionality of two output vectors is expressed by polynomial equations in the homogeneous input, which then vanish identically.

When \eqref{height} holds, divide $T$ by $\lambda$. Its last row is the height row so its action on the height-one chart is affine. Conversely any affine equivalence homogenizes to such a matrix with $\lambda=1$.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=.84,line join=round]
\coordinate (o) at (0,0);
\foreach \x/\y in {-2.0/3.1,-.9/4.1,1.8/4.1,2.4/3.1}{
\draw[ink!55] (o) -- (1.25*\x,1.25*\y);}
\filldraw[fill=sea!14,draw=sea,very thick](-2,3.1)--(-.9,4.1)--(1.8,4.1)--(2.4,3.1)--cycle;
\node[ink] at (0,3.57) {$P$};
\node[below] at (o) {$0$};
\node[right] at (2.55,3.15) {$\ell=1$};
\draw[thick,ink,-{Stealth}] (3.65,2)--node[above] {$T$}(5.35,2);
\begin{scope}[xshift=8.4cm]
\foreach \x/\y in {-2.0/3.1,-.9/4.1,1.8/4.1,2.4/3.1}{
\draw[ink!55] (0,0) -- (1.25*\x,1.25*\y);}
\filldraw[fill=rust!12,draw=rust,very thick] (-1.40,2.17)--(-.72,3.28)--(1.98,4.51)--(2.4,3.1)--cycle;
\node[ink] at (.65,3.24) {$P'$};
\node[below] at (0,0) {$0$};
\node[right] at (2.45,3.1) {$\ell'=1$};
\end{scope}
\end{tikzpicture}
\caption{A schematic view of a cone isomorphism followed by taking the height-one section. In the projective problem the two height functionals can choose different sections of an identified cone. In the affine problem their rays must agree.}
\end{figure}

\subsection{V-descriptions}

Use the columns $(v,1)$, one per vertex. By Lemma~\ref{coneprojective}, projective comparison is exactly Corollary~\ref{rays} on these columns. Necessity uses preservation of extreme rays. For sufficiency, the mapped rays generate the target cone and the map is invertible.

Affine comparison here needs only one rational projector per input. Put the columns into $A$. For an aligned target $\widetilde A'$, one needs $TA=\widetilde A'$ exactly. This holds precisely when the row spaces agree. Any such $T$ preserves height because both matrices have last row all ones and the columns of $A$ span the ambient space. Equality of row spaces amounts to equality of the projectors \eqref{uno}. Encode their exact rational entries by colours on ordered pairs of coordinates and apply Lemma~\ref{encode}. An affine equivalence can be recovered on a basis. This is the fixed-generator method of \cite{BDPRS} in homogeneous coordinates.

\subsection{H-descriptions}

Suppose $P$ has facets $a_i^\T x\le b_i$. Use the dual cone convention $K^*=\{u:u^\T y\ge0\ \forall y\in K\}$. Form
\[
                  u_i=(-a_i,b_i)\in V^* .
\]
We assert that $K(P)^*$ has just the positive rays of the $u_i$ as extreme rays. The inequalities $u_i^\T(x,t)\ge0$ give the correct positive-height part of $K(P)$. At height zero the only solution is zero since $P$ has no nonzero recession direction. If a negative-height point satisfied all the inequalities, adding a suitable positive multiple of any height-one feasible point would give a height-zero solution. There are at least two different height-one points, and at most one choice could make the sum zero. This is impossible. Thus these inequalities alone describe $K(P)$.

The inequalities are irredundant since their restrictions to height one are. By polyhedral duality the $u_i$ generate the dual and no generator is in the cone of the others \cite{Sch,Zie}. The dual is pointed, so its extreme rays are exactly the listed rays. To see the last step directly, if $u_i$ splits as a sum of two elements of the dual, expand both in the generators. A total coefficient of $u_i$ smaller than one contradicts irredundancy, and one larger than one contradicts pointedness. Equality forces all other coefficients to vanish.

An isomorphism $T$ of primal cones sends dual cones to one another by $T^{-\T}$. The converse holds by the bipolar identity for closed convex cones. We can therefore apply Corollary~\ref{rays} in $V^*$ using the facet list alone. For affine comparison append the positive ray of $\ell$ with a unique colour and similarly in the target. The resulting extra condition
\[
                       T^{-\T}\ell=\mu\ell',
                       \qquad \mu>0
\]
is precisely \eqref{height} with $\lambda=1/\mu$, writing functionals as columns. No enumeration of the vertices is involved.

\begin{proof}[Upper bounds in Theorem~\ref{main}]
Apply the preprocessing and then the corresponding V- or H-reduction. For the H-reduction invert and transpose the recovered rational representative to obtain one in the primal coordinates. In the affine case divide by the height multiplier. Inversion, multiplication and the coordinate changes preserve polynomial bit bounds by rational elimination. Lemma~\ref{encode} and Corollary~\ref{rays} recover exactly the induced permutations. The added height has a unique colour and adds no choice of permutation.
\end{proof}

\section{A lower bound preserving individual maps}\label{hard}

Theorem~3 of Kaibel and Schwartz \cite{KS} already supplies the decision lower bounds, including restrictions to simple or simplicial polytopes. We give a direct construction for the unrestricted problems with an additional purpose. There will be exactly one projectivity for each graph isomorphism, and that projectivity will be affine. This allows a comparison of witness counts as well as decision problems.

\subsection{A graph of facets}

For now let $G=(V,E)$ be simple, triangle-free and of minimum degree at least two, with $v=|V|\ge4$. Define the full-dimensional polytope
\begin{equation}\label{trunc}
 Q_G=\left\{x\in[0,1]^V:
                      x_i+x_j\le\tfrac32\quad(ij\in E)\right\}.
\end{equation}
Its facets are the coordinate facets $L_i$ at zero and $H_i$ at one, and the facets $B_{ij}$ at $x_i+x_j=3/2$. Indeed the vector with all coordinates $1/4$ is interior. For either coordinate facet, fixing the other entries to $1/4$ makes just that inequality tight. The same holds for the sum facet with its two entries $3/4$ and all others $1/4$. Thus no constraint is redundant.

On these facets put an edge for every \emph{disjoint} pair. Denote the resulting graph by $J_G$.

\begin{lemma}\label{disj}
The complete edge list of $J_G$ is
\[
       L_iH_i,\qquad
       H_iH_j\quad(ij\in E),\qquad
       L_iB_{ij},\ L_jB_{ij}\quad(ij\in E).
\]
\end{lemma}

\begin{proof}
The listed pairs cannot meet by the coordinate bounds and the sum constraints. Two lower facets meet at zero. A lower facet meets any different-index upper facet by taking the unit vector of the upper index. Two upper facets with indices forming a nonedge meet by taking both entries one and all others zero.

The vector with all entries $3/4$ belongs to every sum facet. A nonincident lower facet can be reached from this vector by setting its entry to zero. An incident upper facet meets a sum facet by taking the respective entries $1,1/2$ and the rest zero.

Finally consider $H_i$ and $B_{jk}$ for three distinct vertices. At most one of $j,k$ is adjacent to $i$ by triangle-freeness. Set $x_i=1$. Give the adjacent endpoint, if any, value $1/2$ and the other endpoint value one. When neither is adjacent choose either assignment. All remaining coordinates can be zero. This is feasible and proves the last required incidence.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[every node/.style={font=\small},
lo/.style={circle,draw=sea,fill=sea!9,minimum size=10mm},
hi/.style={circle,draw=ink,fill=ink!6,minimum size=10mm},
su/.style={rectangle,rounded corners,draw=rust,fill=rust!6,minimum size=10mm}]
\node[hi] (i) at (0,0) {$H_i$};
\node[hi] (j) at (6,0) {$H_j$};
\node[lo] (a) at (0,1.8) {$L_i$};
\node[lo] (b) at (6,1.8) {$L_j$};
\node[su] (s) at (3,1.8) {$B_{ij}$};
\draw[ink,thick] (i)--(j);
\draw[sea,thick] (a)--(i) (b)--(j);
\draw[rust,thick] (a)--(s)--(b);
\draw[ink,dashed] (i)--(-1,0) (j)--(7,0);
\draw[rust,dashed] (a)--(-1,1.8) (b)--(7,1.8);
\end{tikzpicture}
\caption{An edge $ij$ gives this part of $J_G$. The only vertices of degree two are the sum facets. Their neighbours identify the lower facets. The remaining induced graph is $G$.}
\end{figure}

\begin{proposition}\label{recover}
Restriction to the upper facets identifies the isomorphisms of face lattices of $Q_G,Q_{G'}$ with the isomorphisms $G\to G'$. Each such isomorphism is realized by exactly one projectivity. It is a coordinate permutation.
\end{proposition}

\begin{proof}
The degree of $H_i$ and that of $L_i$ in $J_G$ are both $1+\deg_G(i)\ge3$, whereas the $B_{ij}$ have degree two. The neighbours of the latter form the entire set of lower facets. The remaining vertices, the upper facets, induce $G$. The action on these determines the lower facets by the unique lower neighbour of each upper facet. It determines each sum facet by its pair of neighbours. Face lattice isomorphisms preserve disjointness, so they induce graph isomorphisms in this way. The action on facets determines the whole face lattice since all faces are intersections of facets, allowing the empty intersection for the polytope. Every graph isomorphism acts by the corresponding coordinate permutation on the inequalities in \eqref{trunc}.

It remains to exclude different maps inducing the same facet action. By composing with a coordinate permutation it suffices to consider a projective automorphism fixing every facet. In homogeneous coordinates $z_i,z_0$ with $z_0$ height, it fixes the projective spans of the coordinate facets. Its linear representative therefore has
\[
              z'_i=c_i z_i,\qquad
              z'_0-z'_i=b_i(z_0-z_i)
\]
for nonzero $b_i,c_i$. Comparing $z'_0=b_i z_0+(c_i-b_i)z_i$ at two different indices gives $c_i=b_i$ for each $i$ and all $b_i$ equal. The representative is scalar, as desired.
\end{proof}

\subsection{Removing the restrictions on the graph}

Here is a uniform way to pass from arbitrary finite simple graphs to those used in \eqref{trunc}. Start with all vertices of one colour and adjoin an isolated vertex of a fresh colour. Subdivide every edge once, using a third colour for its new vertex. The vertices of the first colour and the pairs of them joined to a common subdivision vertex recover the original graph. Isomorphisms extend uniquely since the original graph is simple, and the new isolated vertex is distinguished. This intermediate coloured graph has no triangles.

Now use just the colour-removing attachment in the proof of Lemma~\ref{encode}. Each attachment has no triangles because its internally disjoint paths all have length at least two and the connection to the old graph is a bridge. Its internal vertices have degree at least two. The original and subdivision vertices have degree at least five, as does the distinguished vertex. The resulting graph $G$ has at least four vertices, even for empty input. Every isomorphism of the original graphs extends uniquely to the new graphs, and every isomorphism of the new graphs restricts to one of the old. With three colours the numbers of vertices and edges are bounded by a constant times one plus the original number of vertices and edges.

\subsection{The opposite description by polarity}

Equation~\eqref{trunc} directly yields a polynomial-size H-description with bounded coefficients. To get a polynomial-size V-description let $u=\one/4$ and take the ordinary Euclidean polar
\[
                 Q_G^\diamond=(Q_G-u)^\circ
                 =\{y:\ip{y}{x-u}\le1\text{ for all }x\in Q_G\}.
\]
Since $u$ is interior, the polar is bounded with the origin in its interior. Its vertices, one for each facet of $Q_G$, are
\begin{equation}\label{polar}
               -4e_i,\quad \tfrac43 e_i,\quad
                   e_i+e_j\quad(ij\in E).
\end{equation}
Indeed after translating by $u$, the lower and upper coordinate bounds have right sides $1/4$ and $3/4$ respectively, and each sum inequality has right side one.

\begin{lemma}\label{polarmap}
Between two polars in \eqref{polar} each projective equivalence is the coordinate permutation induced by exactly one graph isomorphism.
\end{lemma}

\begin{proof}
Coordinate permutations preserve $u$ and act orthogonally, so every graph isomorphism gives such an equivalence. Conversely the dual cone of $K(Q_G-u)$ has extreme rays through $(-y,1)$ with $y$ ranging over \eqref{polar}. The sign change in the first block identifies it with $K(Q_G^\diamond)$. By inverse transpose and this fixed sign change, projectivities between the polars correspond bijectively to projectivities between the translated primal polytopes. The correspondence preserves composition and acts on a coordinate permutation by the same permutation. Translation to and from $u$ likewise commutes with it. Proposition~\ref{recover} proves the result.
\end{proof}

\begin{proof}[Lower bounds in Theorem~\ref{main}]
Use the restriction-removing graph construction and then $Q_G$ for the H-inputs or $Q_G^\diamond$ for the V-inputs. The constructions are polynomial in the size of an explicit graph. Proposition~\ref{recover} and Lemma~\ref{polarmap} give the required correspondence for projective equivalence, and every witnessing permutation is affine as well. This completes the four lower bounds.
\end{proof}

\begin{corollary}\label{parsimonious}
Counting the distinct induced permutations of vertices for two V-inputs or of facets for two H-inputs, in either the projective or the affine problem, is equivalent by parsimonious polynomial-time reductions to counting graph isomorphisms. The lower bounds hold on families where every induced permutation determines a unique geometric map.
\end{corollary}

\begin{proof}
For the upper reduction use the bijections in Theorem~\ref{systems}, Corollary~\ref{rays} and the rational projector comparison, together with the unique extensions of Lemma~\ref{encode}. The exceptional fixed yes-instance has exactly one graph isomorphism. For the lower reduction every extension just proved is unique. This counts each induced permutation once, independently of the number of positive scale vectors producing it.
\end{proof}

\section{Simultaneous primal and dual data}\label{mixed}

An affine H-input with marked interior points, or a projective V-input with specified supporting hyperplanes, includes objects transforming by both a linear map and its inverse transpose. The common scaling theorem handles this coupling directly. The argument also works when neither family spans its ambient space.

\subsection{A diagram of three spaces}

Let $X=\R^p$, $Y=\R^q$, and let $V$ be another real vector space with specified coordinates. Consider rational linear maps
\begin{equation}\label{diagram}
                         X\xrightarrow{A}V\xrightarrow{B}Y .
\end{equation}
The columns of $A$ specify primal vectors and the rows of $B$ specify covectors. There are coordinate permutations of $X$ and $Y$, possibly subject to colours and additional fixed-arity relations. After such permutations have aligned two diagrams, we ask for positive diagonals $D$ on $X$ and $E$ on $Y$ and a linear isomorphism $T:V\to V'$ such that
\begin{equation}\label{commute}
                   T A=A'D,\qquad B'T=E B.
\end{equation}
The second condition transports each covector by the inverse transpose up to a positive multiple. The test permits zero columns or rows with the natural interpretation of \eqref{commute}.

Associate to the diagram three distinctly coloured subspaces of $X\oplus Y$:
\begin{equation}\label{triple}
 \begin{aligned}
    S_1&=\ker A\oplus0,\\
    S_2&=0\oplus\im B,\\
    S_3&=\{(x,BAx):x\in X\}.
 \end{aligned}
\end{equation}
The first two control the possible changes at each end. The third couples them. The dimension of the middle space is retained as a separate integer.

\begin{lemma}\label{lift}
Assume $\dim V=\dim V'$. Given fixed $D,E$ as above, there exists $T$ satisfying \eqref{commute} if and only if $D\oplus E$ takes each space in \eqref{triple} to its primed counterpart. If the data and $D,E$ are rational, one can obtain $T$ by polynomial-time rational linear algebra.
\end{lemma}

\begin{proof}
The three conditions on the subspaces are exactly
\[
    D\ker A=\ker A',\qquad
    E\im B=\im B',\qquad B'A'D=EBA .
\]
They are immediate from \eqref{commute}. For the converse set
\[
        U=\im A,\qquad K=\ker B,\qquad J=U\cap K,
\]
and use primes in the target. The first condition makes $T_0(Ax)=A'Dx$ a well-defined isomorphism $U\to U'$. The third gives $B'T_0=EB$ on $U$. Consequently $T_0$ maps $J$ onto $J'$. The second condition and equality of the ambient dimensions imply $\dim K=\dim K'$.

Choose bases of $J$ and $J'$ matched by $T_0$, and extend them to bases of $K$ and $K'$. Mapping the additional vectors in pairs gives an isomorphism on $K$ agreeing with $T_0$ on $J$. Together these maps define an isomorphism $T_1$ of $U+K$ onto $U'+K'$ and satisfy $B'T_1=EB$ there.

Choose $y_1,\dots,y_l$ forming a basis of a complement of $B U$ in $\im B$. The vectors $Ey_i$ give a corresponding complement of $B'U'$ in $\im B'$. Choose arbitrary lifts $z_i,z'_i$ with $Bz_i=y_i$ and $B'z'_i=Ey_i$. The $z_i$ span a complement of $U+K$, since the induced map $V/(U+K)\to\im B/BU$ is an isomorphism. The primed version holds as well. Send $z_i$ to $z'_i$ to extend $T_1$. This is the required $T$. The construction uses a fixed number of basis extensions, kernel computations, lifts and changes of basis. Each can be made by elimination on polynomial-size rational matrices.
\end{proof}

\begin{theorem}\label{flags}
For diagrams \eqref{diagram} the pairs of coordinate permutations admitting \eqref{commute} are represented bijectively by the isomorphisms of one pair of ordinary graphs constructible in deterministic polynomial time. This holds with additional colours and relations of bounded arity. In particular the simultaneous comparison of lists of positive primal rays and positive dual rays under one linear isomorphism is reducible to graph isomorphism with polynomial-bit rational recovery.
\end{theorem}

\begin{proof}
Reject unequal ambient dimensions. Mark coordinates in $X$ and $Y$ with different sorts so that each permutation preserves their partition. Apply Theorem~\ref{systems} to the triple, retaining its three colours. The transformation of $S_3$ is an ordinary coordinate action because the subspace is the graph of a map. In particular the permitted common diagonal on the sum is exactly $D\oplus E$. Lemma~\ref{lift} gives the desired equivalence after every possible alignment. The data \eqref{triple} have bases of polynomial bit length. The rational diagonal recovered by Lemma~\ref{forest} thus yields the rational middle map asserted.
\end{proof}

The result needs no independence assumptions on the two lists. The pairing matrix $BA$ alone would lose information in this generality. For example, if all columns of $A$ lie in the common kernel of the rows of $B$, then $BA=0$ for any such primal list, even if their linear dependence relations differ.

\subsection{Marked polytopes and polarity}

Suppose a bounded full-dimensional polytope is given by its vertices. Add marked points in its affine chart and marked hyperplanes described by nonzero homogeneous covectors. For a projectivity required to preserve positive sides, keep the specified orientations. A hyperplane without a preferred side can be included by using both signs of its covector, with the pair relation from Section~\ref{graphs}. Do the same for projective point marks when no sign is specified. In the special case of a point in the polytope its height-one choice has the correct positive sign for every cone equivalence. Marks at infinity in projective coordinates may also be supplied as pairs.

\begin{corollary}\label{marks}
With either like input convention, projective and affine equivalence of bounded rational polytopes with additional finite rational point and hyperplane marks and explicit bounded-arity relations on those marks reduce to graph isomorphism. The reduction uses polynomial bit size even if only some of the facets or only some of the vertices are marked.
\end{corollary}

\begin{proof}
Use the original extreme rays or the original dual extreme rays as appropriate. Include the marked vectors and covectors as distinct extra sorts in Theorem~\ref{flags}. The original sort forces the cone isomorphism by Lemma~\ref{coneprojective}. For affine maps include the distinguished height covector, irrespective of the side of the original description. Extra relations enforce the indicated comparisons. Unoriented marks require only existence of a signed lift. If the relations refer to marks rather than their signed lifts, use one additional element per mark in the finite structure and link it to its representatives.
\end{proof}

Suppose now that both the vertex and facet lists are available. The combined matrix of pairings between the homogeneous vertices and facet covectors is a slack matrix. Both homogeneous systems span. In this case $\ker A=\ker BA$ and $\im B=\im BA$, so the third space in \eqref{triple} already determines the other two. For recognition of slack matrices among arbitrary nonnegative matrices see \cite{Slack}. This recovers the slack matrix description of projective equivalence \cite{GMTW}. In contrast, no step of the H- or V-reduction in Section~\ref{bounded} requires completing a partial list to form a full slack matrix.

For a full-dimensional polytope containing the origin in its interior, the same argument permits an interchange of vertex and facet data on passing to its polar. For comparisons to a supplied polar, one can enforce a prescribed matching of labels by giving each matched pair a common distinctive colour across inputs. This concerns projective maps realizing such data. Self-duality with respect to an inner product imposes additional restrictions on the slack data \cite{GL}. An arbitrary order-reversing automorphism of an abstract face lattice need not come from this operation.

\subsection{Matrix scaling and permutations}

A separate consequence uses only the graph of a matrix. Given rational matrices $M,M'$ of the same rectangular size, ask for row and column permutations such that after alignment
\begin{equation}\label{matrix}
                      M'=E M D^{-1}
\end{equation}
with $D,E$ positive diagonal. Entries of either sign and zero rows or columns are allowed.

\begin{proposition}\label{matrices}
The comparison \eqref{matrix} is graph isomorphism complete. Its permitted permutation pairs are represented bijectively by graph isomorphisms. One may require the same two permutations and the same two diagonals for a list of such matrices.
\end{proposition}

\begin{proof}
For each matrix take the space $\{(x,Mx):x\in X\}$. Mark the source and target coordinate blocks separately. The common action in Theorem~\ref{systems} gives precisely \eqref{matrix}, and one may distinguish the list entries or permit a permutation of equally coloured entries.

For hardness take the vertex-edge incidence matrix of a finite simple graph, with entries zero or one. Its support after row and column permutations determines incidence. A positive rescaling cannot change this support. Thus every solution restricts to a graph isomorphism. Conversely a graph isomorphism has a unique induced edge permutation and works with unit scales. The explicit vertex count records isolated vertices. If the input convention requires a nonempty column set one can first use the decorated graphs in Section~\ref{hard}.
\end{proof}

In the single-matrix case one can see the exchange equations directly by pivoting on $X$ in the graph of $M$. Each nonzero entry is an edge between a row and a column. After alignment one checks signs and then the products of entry ratios around cycles with alternating exponents. The spanning forest description in Lemma~\ref{forest} generalizes this familiar check to several subspaces with overlapping pivot sets.

\section{The face at infinity}\label{unbounded}

One can also compare unbounded rational polyhedra. Here the height functional has a zero set on the homogeneous cone, and preserving this zero set is the projective requirement. Preserving the functional up to scale remains the affine requirement.

For this section a V-description consists of a nonempty finite point list and finite direction and line lists specifying
\begin{equation}\label{Vpoly}
 P=\conv\{x_i\}+\cone\{u_j\}+\Span\{w_l\}.
\end{equation}
The direction and line lists may be empty. A cone is the set of nonnegative linear combinations of its generators, with the empty cone of generators giving $\{0\}$. The H-description remains a system of weak affine inequalities. Polyhedra are required to be nonempty. Equivalences are taken in their intrinsic hulls, with a projectivity defined on every point and mapping onto the whole target as before.

\begin{theorem}\label{unboundedthm}
Projective and affine equivalence of rational polyhedra with two H-descriptions or two V-descriptions are each graph isomorphism complete. This includes polyhedra with lineality. A realizing transformation of polynomial rational bit length exists on every positive instance.
\end{theorem}

\subsection{Closure and the missing face}

Work in affine coordinates of the full hull. Put
\[
  K=\overline{\{\lambda(x,1):x\in P,\ \lambda>0\}},
  \qquad F=K\cap\ker\ell .
\]
The positive height part consists precisely of the indicated points with $\lambda>0$ since $P$ is closed. If $P$ is given by $a_i^\T x\le b_i$, then
\begin{equation}\label{coneH}
 K=\{(y,t):t\ge0,\quad a_i^\T y\le b_i t\text{ for every }i\}.
\end{equation}
For $t>0$ this is immediate, and every feasible $(y,0)$ is the limit of $(y+\epsilon x,\epsilon)$ with $x\in P$ fixed. Thus $F$ is exactly the recession cone of $P$ at height zero. For a V-description the generators of $K$ are $(x_i,1)$, $(u_j,0)$ and both signs of $(w_l,0)$. The finitely generated cone is closed \cite{Sch,Zie}. Its positive height part agrees with the homogenization of \eqref{Vpoly}, and any of its height-zero points can be approached by adding a small positive multiple of $(x_1,1)$.

\begin{lemma}\label{missing}
An invertible homogeneous map $T$ represents a projective equivalence after choice of overall sign if and only if, with that sign,
\[
                    TK=K',\qquad TF=F'.
\]
The additional condition for an affine equivalence is \eqref{height}.
\end{lemma}

\begin{proof}
Nonvanishing of the transformed height on $P$ gives one sign by connectedness. With the positive sign the transformation maps the positive height part of $K$ onto the positive height part of $K'$, since it respects positive multiples and the projective image is surjective. Taking closures gives equality of cones. Subtracting the positive height parts as sets gives equality of the missing faces. Conversely the two equalities ensure the positive height parts map onto one another. The affine criterion is the same as in Lemma~\ref{coneprojective}.
\end{proof}

For instance, $P=[0,\infty)$ has the quadrant in coordinates $(y,t)$ as its homogeneous cone. The interchange of $y$ and $t$ preserves the cone and interchanges its axes. It fails the face condition, and indeed the fractional transformation $x\mapsto1/x$ is undefined at zero.

\subsection{Removing lineality without changing the problem}

Write $L_K=K\cap(-K)$ for the lineality space. This is contained in $F$. The image $\bar K$ in the quotient by $L_K$ is a pointed cone, and the height functional descends to a nonzero functional $\bar\ell$. For pointedness, two elements of $K$ with opposite nonzero quotient classes would have sum in $L_K$, which would put the negative of either element in $K$. Denote the quotient map by $p$. Since $K+L_K=K$,
\begin{equation}\label{quotient}
    K=p^{-1}(\bar K),\qquad
    F=p^{-1}(\bar K\cap\ker\bar\ell).
\end{equation}
Consequently the comparison reduces to equality of lineality dimensions and the corresponding comparison of the pointed quotients. In one direction any equivalence preserves lineality and induces the quotient map. Conversely choose linear splittings of the quotient maps and any isomorphism of the two lineality spaces. Use these to lift a quotient isomorphism. The equalities in \eqref{quotient} verify that the lift works, and if the quotient heights are proportional then the lifted heights are as well.

For H-data, lineality is the kernel of all the homogeneous inequality rows in \eqref{coneH}, including $\ell$. For generator data, a generator $g$ belongs to lineality exactly when $-g\in K$, which is a linear feasibility test. The generators passing the test span $L_K$. In fact if $x\in L_K$ has an expression $\sum c_i g_i$ with $c_i\ge0$, then for $c_j>0$,
\[
               -c_j g_j=-x+\sum_{i\ne j} c_i g_i\in K .
\]
Thus every used generator is in $L_K$. These procedures and the rational splittings have polynomial bit cost. The affine hulls used at the start may be found as before for H-inputs or by the span of the point differences and direction and line lists for V-inputs.

\subsection{Comparisons in the pointed quotient}

Drop bars from the notation. The cone is now pointed and full dimensional. Given generators, remove zeros, duplicates up to positive scaling, and redundant generators by conic feasibility tests. In a finitely generated pointed cone the remaining list gives exactly its extreme rays. For projective comparison give a separate colour to the generators in $F$. Since $\ell$ is nonnegative on $K$, every expression of a vector of $F$ uses only those generators with height zero. Thus preserving the marked set is equivalent to preserving the face. Apply Corollary~\ref{rays}. For affine comparison use the primal list together with the marked dual ray of $\ell$ in Theorem~\ref{flags}.

For H-data restrict the inequalities in \eqref{coneH} to a rational complement of the lineality. Remove redundant rows, retaining one representative of every facet, including a height row if it is essential. A deleted height row does not mean discarding the height functional as a separate datum. In the projective problem colour those extreme rays of $K^*$ whose defining forms vanish on all of $F$. Each test is a rational linear program over $K\cap\ker\ell$. A nonnegative form fails to vanish there if and only if it takes a value at least one there, by homogeneity.

The intersection of $K$ with all those marked kernels is exactly $F$. Indeed $\ell\in K^*$ is a nonnegative combination of the extreme dual rays. Each term with positive coefficient vanishes everywhere on $F$, because the sum vanishes there and all terms are nonnegative. A point satisfying the marked equalities thus has height zero. This proves that the dual coloured comparison recovers precisely the desired projectivities. For affine comparison append the distinctly marked ray of $\ell$ itself. If that ray coincides with a listed dual extreme ray, the repeated occurrence with a separate colour works by Corollary~\ref{rays}.

\begin{proof}[Proof of Theorem~\ref{unboundedthm}]
The constructions obtain polynomial-time upper reductions after quotienting without switching from a supplied inequality list to a vertex enumeration or conversely. The rational lift above and Theorem~\ref{flags} give rational representatives. The lower bounds already hold on bounded inputs by Theorem~\ref{main}.
\end{proof}

\section{Geometric maps over a fixed permutation}\label{groups}

\subsection{Components of a realization}

Let $a_1,\ldots,a_m$ be nonzero spanning vectors of $V$ with prescribed positive rays. Put $A=(a_i)_i$ and use the components $\mc$ for the row space of $A$. Then
\[
                  V=\bigoplus_{C\in\mc}V_C,\qquad
                  V_C=\Span\{a_i:i\in C\}.
\]
Indeed, reduce the columns on a pivot basis as in Section~\ref{edgesec}. Each summand has its own pivot coordinates and the basis columns in it span exactly those coordinates.

Consider a linear map $T$ with $Ta_i=d_i a_i$ for $d_i>0$. It stabilizes each indicated ray, irrespective of repetitions. Since the $a_i$ span, it is invertible. By \eqref{TAD} and Lemma~\ref{intrinsic}, $d_i$ is constant on each component. Conversely every such assignment yields an invertible linear map on the direct sum. This proves the following statement, consistent with the decomposition of projective symmetries in \cite{BDPRS}.

\begin{proposition}\label{fiber}
For a spanning positive-ray comparison and any feasible permutation, the linear maps realizing it are a fixed realizing map composed on the right with a separate positive scalar on each component of the source. Modulo an overall positive scalar the parameter space is $(\R_{>0})^{|\mc|-1}$.
\end{proposition}

\begin{proof}
The inverse of one realizing map composed with any other fixes the source rays individually. Apply the preceding characterization. Normalize one of the component scalars to one to pass to the projective class.
\end{proof}

For a bounded polytope one can read the components from the homogeneous vertex matrix. This makes the number of projectivities realizing a fixed permutation either one or infinite. There is a unique affine map over any feasible vertex permutation since the vertices affinely span. The same uniqueness holds for an affine facet permutation, because it determines the induced vertex permutation through the incidences. The latter is a statement about the maps and does not require computing the incidences.

\subsection{A simultaneous choice of lifts}

It is useful to separate the freedom in Proposition~\ref{fiber} from the finite group. Let $\Gamma$ consist of the permutations of the ray occurrences induced by positive linear symmetries, preserving any given occurrence colours. To handle repeated rays consider the group of \emph{pairs} $(T,\pi)$ with $Ta_i$ on the ray of $a_{\pi(i)}$. The projection to $\Gamma$ has kernel the component scalars. Balancing provides a simultaneous choice of lifts that respects multiplication.

\begin{theorem}\label{split}
Over $\R$, the group of pairs is a semidirect product of the component scalars with $\Gamma$, with $\Gamma$ permuting the components. One can take the lifts to preserve a common positive definite inner product. For a finite collection of configurations one can make such choices compatibly with composition of all realizing permutations between them.
\end{theorem}

\begin{proof}
Use $\widehat A=A D_{t_*}$ and let $\widehat a_i$ denote its columns. For every $\pi\in\Gamma$, the balanced projector is fixed by simultaneous row and column permutation, by Theorem~\ref{equiv}. Thus $\widehat A$ and $\widehat A\Pi$ have the same row space, so there is exactly one linear map $T_\pi$ satisfying
\[
                      T_\pi\widehat a_i=\widehat a_{\pi(i)}.
\]
This realizes the original occurrence permutation since all rescalings were positive. Uniqueness gives $T_\pi T_\tau=T_{\pi\tau}$ and the identity lifts to the identity. Conjugating a component scalar by $T_\pi$ acts by permuting the summands, since the components are intrinsic and $T_\pi$ maps $V_C$ to $V_{\pi(C)}$. Proposition~\ref{fiber} proves the asserted product description.

Averaging an inner product over the finite group gives the invariant metric. More explicitly, the inverse of $\widehat A\widehat A^\T$ is its matrix in the given coordinates, because $T_\pi\widehat A\widehat A^\T T_\pi^\T=\widehat A\widehat A^\T$. For several configurations choose one minimizing point for each. Any allowed permutation from one to another matches their balanced projectors by Theorem~\ref{equiv}, hence gives the unique map carrying each chosen scaled vector to its partner exactly. Uniqueness again yields composition.
\end{proof}

\begin{example}[Rational representatives versus rational group actions]
Take the four vectors $e_1,e_2,(1,1)^\T,(2,1)^\T$ in $\R^2$. The matrix
\[
                     T=\begin{pmatrix}0&2\\1&0\end{pmatrix}
\]
interchanges the first two rays and the last two rays. The exchange graph is connected, so every linear lift of this occurrence permutation is $cT$ for a single $c>0$. Since $T^2=2I$, a lift of order two requires $c=1/\sqrt2$. There is no rational such lift although $T$ itself is rational. Consequently the recovery of one rational map per permutation does not imply that the lifts can be chosen as a rational homomorphism.
\end{example}

\subsection{Search and the finite group}

The graph reductions have two standard algorithmic consequences. First, a decision oracle for graph isomorphism suffices to find a particular allowed permutation. Fix successive images of graph vertices by giving the chosen source and target vertices matching fresh colours and testing the remaining possibilities. The colours can be removed as in Lemma~\ref{encode}. At every successful step at least one extension remains. This takes polynomially many calls. The rational recovery procedure then supplies a geometric witness.

Second, one can obtain generators for the induced permutation group without listing all the permutations. For a fixed graph, order its vertices and consider the successive subgroups fixing each initial segment pointwise. For each such subgroup use the same search to obtain one representative taking the next vertex to each possible image. Every element factors as a chosen representative times an element of the next subgroup. Taking the union of the representatives therefore gives generators. In the two-input construction for an automorphism problem use the same computed table twice, so restriction identifies the graph automorphism group with the permutation group under discussion. This yields a polynomial-time Turing reduction for generators and the group order, the latter also given by the product of the orbit sizes. For permutation group algorithms more generally see \cite{Seress}.

Combining the decision reduction with the quasipolynomial graph isomorphism algorithm \cite{Babai,Helfgott} gives deterministic quasipolynomial time in the binary input length for decision, search and these finite group tasks. The number and sizes of graph queries in the search procedure are polynomial. The computation of generators refers to the discrete image on the specified occurrences. For the spanning positive-ray problem the remaining continuous kernel was described separately in Proposition~\ref{fiber}.

\section{Sections of a simplex}\label{sections}

We finish the applications with a distinction between intrinsic projective comparison and a constrained comparison that remembers an ambient simplex. Write
\[
 \Delta^{m-1}=\{x\in\R^m:x\ge0,\ \one^\T x=1\},
 \qquad C_M=\{x\in\Delta^{m-1}:Mx=0\}.
\]
One may impose affine equalities as well, since the right side can be multiplied by $\one^\T x$ before moving it to the left. The matrix $M$ is rational. We assume the section is nonempty, which is testable by linear programming. A positive monomial transformation $H$ acts on the simplex by
\begin{equation}\label{renorm}
                      x\longmapsto\frac{Hx}{\one^\T Hx}.
\end{equation}
The allowed coordinate permutations may preserve specified colours.

\begin{proposition}\label{simplex}
Comparison of two rational sections under \eqref{renorm} is graph isomorphism complete. The reduction to graphs recovers exactly the possible coordinate permutations. Comparison under permutations alone is likewise graph isomorphism complete.
\end{proposition}

\begin{proof}
Compute
\[
          J_M=\{i:\max_{x\in C_M}x_i>0\},\qquad
          U_M=\{x:Mx=0,\ x_i=0\text{ for }i\notin J_M\}.
\]
The cone of the section is $U_M\cap\R_{\ge0}^m$. This holds because a nonzero element of the latter has positive sum and can be normalized. The cone spans $U_M$. Indeed an average of maximizing points for $i\in J_M$ is strictly positive on all of $J_M$ and can be perturbed in either direction along any vector of $U_M$ by sufficiently small amounts while remaining in the cone. It follows that \eqref{renorm} takes one section onto the other precisely when $H U_M=U_{M'}$. The forward implication takes spans. The reverse uses that $H$ preserves the orthant in both directions. Apply Theorem~\ref{systems} to the single space $U_M$. For permutations alone apply the rational projector test. The vanishing coordinates remain present throughout.

For hardness, use $Q_G$ from Section~\ref{hard}, with $d_i$ the degree of $i$ and $s=2|V|+|E|$. Assign one coordinate to each facet by
\begin{equation}\label{weights}
 \begin{aligned}
  \lambda_{L_i}&=(6+2d_i)x_i/(3s),\\
  \lambda_{H_i}&=6(1-x_i)/(3s),\\
  \lambda_{B_{ij}}&=(3-2x_i-2x_j)/(3s).
 \end{aligned}
\end{equation}
The linear terms cancel in the sum and the constants total one. The map is affine and injective on the ambient $\R^V$ by the lower coordinates. Its image intersected with the simplex is exactly the image of $Q_G$ since the coordinates are nonnegative multiples of its slacks with strictly positive coefficients. Equations for the affine image are obtained by substitution from the lower coordinates and have polynomial size.

Any graph isomorphism acts by a coordinate permutation on \eqref{weights}. Conversely \eqref{renorm} induces a projectivity between the sections, hence between the underlying $Q_G$ after composition with the affine embeddings and inverses. By Proposition~\ref{recover} this determines a graph isomorphism. Every coordinate of \eqref{weights} vanishes on its own facet and no other facet identically. Thus even the coordinate permutation is forced by the graph isomorphism. This proves both lower bounds.
\end{proof}

For comparison that forgets the surrounding simplex, the sections are just H-polytopes in their affine hulls. They include every bounded rational polytope up to affine equivalence in polynomial description length. To see this, first reduce to full dimension. For the inequalities $a_i^\T x\le b_i$ the slack map
\[
                     x\longmapsto (b_i-a_i^\T x)_i
\]
is injective since the normals span by boundedness. Choose a rational number $L>0$ strictly above the maximum of the sum of slacks on the polytope, using a linear program. Divide the slack vector by $L$ and append the coordinate one minus its coordinate sum. The affine image meets the larger simplex exactly along the embedded polytope. This exhibits an explicit presentation of the scope of the intrinsic comparison problem. Under \eqref{renorm} the extra coordinate and the vanishing sets may carry information beyond the intrinsic polytope.

\section{Examples and precision}\label{examples}

\subsection{Why the diagonal cannot always be uniform}

Take a rank-two matrix with columns
\[
                     e_1,\ e_1,\ e_1,\ e_2,\ e_1+e_2 .
\]
The exchange graph for pivots 1 and 4 is connected. The sum of the first three coordinates of any point of the basis polytope is at most one, so the vector with all coordinates $2/5$ is infeasible. The forest construction still gives the prescribed interior margin $\delta=1/50$.

In fact the rule \eqref{lex} produces
\[
 c_1=c_2=c_3=(1-\delta)/3,\qquad
 c_4=c_5=(1+\delta)/2 .
\]
The tightened rank-one constraint gives $c_1+c_2+c_3\le1-\delta$ by transferring from coordinate 4 to the first block. The value displayed attains the largest possible minimum coordinate if it is feasible. The basis polytope requires nonnegative entries of sum two and at most one on each of the three parallel classes $\{1,2,3\},\{4\},\{5\}$. These are exactly the necessary subset bounds by Lemma~\ref{baseineq}, and they survive each permitted transfer. Attainment forces equality of the first three coordinates. Maximizing the fourth smallest then forces equality of the last two. The strict slack on the first class is essential for a finite balancing parameter.

At the other extreme consider the subspace with row matrix
\[
           \begin{pmatrix}
             2&3&0&0&0\\
             0&0&1&0&0\\
             0&0&0&1&-1
           \end{pmatrix}.
\]
The components are $\{1,2\},\{3\},\{4,5\}$. The target is $(1/2,1/2,1,1/2,1/2)$ by symmetry and the component sums. The balanced projector has three diagonal blocks
\[
 \frac12\begin{pmatrix}1&1\\1&1\end{pmatrix},
 \qquad (1),\qquad
 \frac12\begin{pmatrix}1&-1\\-1&1\end{pmatrix}.
\]
The identical target diagonals on the two nonsingleton blocks have not erased the distinction between repeated rays and opposite rays.

\subsection{Small discrepancies at fixed dimension}

Return to Example~\ref{toy} with two labelled lines. The sum of basis polytopes is the segment joining $(2,0)$ to $(0,2)$. Hence $c=(1,1)$. Let $u$ be the ratio of the second diagonal scale to the first. The two scaled slopes are $u,qu$. The first diagonal sum condition reads
\[
                \frac1{1+u^2}+\frac1{1+q^2u^2}=1 .
\]
Its positive solution is $u=q^{-1/2}$. The two balanced projectors are
\begin{equation}\label{two}
        \frac1{1+q}
          \begin{pmatrix}q&\sqrt q\\\sqrt q&1\end{pmatrix},
          \qquad
        \frac1{1+q}
          \begin{pmatrix}1&\sqrt q\\\sqrt q&q\end{pmatrix}.
\end{equation}
For $q=2$ the input has integer entries and the projectors are irrational. For $q=1+2^{-b}$ and $q'=1$ the listed lines are inequivalent and the maximum absolute entry discrepancy of their balanced projectors is
\[
                   \frac{q-1}{2(1+q)} .
\]
Indeed the off-diagonal difference is $(\sqrt q-1)^2/(2(1+q))$, no larger. The discrepancy can thus be exponentially small in the binary input length even for $k=m=2$. This example concerns the required resolution of the projector comparison. It does not place a lower bound on the complexity of all possible algorithms for equivalence.

For a rounding example, let a true entry be $1/2$ in each input and place a boundary between two rounding cells at $1/2$. Two approximations $1/2-\xi/2$ and $1/2+\xi/2$ produce different ordinary cells. Lemma~\ref{colour} joins them. At the same time the lemma permits chains across many true differences, provided their accumulated length is below the separation in Proposition~\ref{uniformgap}. These two effects explain the factor $N$ in the tolerance.

\subsection{A finite discrimination guarantee}

The joint colours can also be constructed for a finite collection of inputs rather than just a pair. Suppose $b$ lists have the same $m,k$ and a common height bound $h$. Use common $g$ as in Proposition~\ref{uniformgap}. Approximate all entries to $\xi_b=g/(100bkm^2)$ and pool the $bkm^2$ approximations. The path argument of Lemma~\ref{colour} now bounds the true difference in one colour by $2bkm^2\xi_b$. This gives graphs representing every comparison in the collection, including each automorphism group, with a common choice of colour names and attachments.

The construction is polynomial in the total length of the collection and preserves composition of the discrete witnesses. It does not provide a graph assigned independently to each input that works unchanged against every future partner. The precision and the grouping of near entries depend on the collection. The ordinary many-one problem asks for a graph pair for the two inputs at hand, and this is exactly the quantifier used in Theorem~\ref{main}.

\end{document}